\documentclass[11pt]{amsart}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=16cm,textheight=23.5cm,hmarginratio=1:1]{geometry}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\numberwithin{equation}{section}

\swapnumbers
\theoremstyle{plain}
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{proposition}[equation]{Proposition}
\newtheorem{corollary}[equation]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[equation]{Definition}
\newtheorem{remark}[equation]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\prob}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ud}{\,\mathrm{d}}
\newcommand{\ave}[1]{\langle #1\rangle}
\newcommand{\cb}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\bk}{\mathbf{k}}
\newcommand{\Csp}{C_{\mathrm{Sp}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Norm}[2]{\lVert #1\rVert_{#2}}
\DeclareMathOperator{\spn}{span}

\begin{document}

\title[Multilinear sparse domination implies convex body domination]{Multilinear sparse domination implies multilinear convex body domination}

\author[S. Kakaroumpas]{Spyridon Kakaroumpas}
\address{Institut f\"ur Mathematik, Julius-Maximilians-Universit\"at W\"urzburg, Emil-Fischer-Str. 41, 97074 W\"urzburg, Germany}
\email{spyridon.kakaroumpas@uni-wuerzburg.de}

\author[S. Lappas]{Stefanos Lappas}
\address{Mathematisches Institut, Rheinische Friedrich-Wilhelms-Universit\"at Bonn, Endenicher Allee 60, 53115 Bonn, Germany}
\email{lappas@math.uni-bonn.de; vlappas@hotmail.com}

\date{}


\begin{abstract}
We show that, for multilinear forms, a sparse bound upgrades to a convex body sparse bound. Specifically, we prove that if an $(m+1)$-linear form satisfies an $(r_1,\ldots,r_m,s)$-sparse bound with $\sum_{j=1}^{m}\frac{1}{r_j}+\frac{1}{s}>1$, then the form obtained by letting it act componentwise on $m$-tuples of functions with values in $\C^{n_1},\ldots,\C^{n_m}$, paired with functions with values in the tensor product $\bigotimes_{j=1}^{m}\C^{n_j}$, satisfies an $(r_1,\ldots,r_m,s)$-sparse bound in terms of tensor products of convex bodies. This extends to the multilinear setting a recent result of Laukkarinen and Lorist. The proof combines their randomization technique with a family of $m+1$ random multipliers that are only $m$-wise independent, and with a multilinear version of the Auerbach reduction. Lastly, our main result yields a sparse bound for iterated commutators of multilinear forms, in which the averages involve the local oscillations of the symbols.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

This paper brings together two areas: sparse domination of multilinear forms and convex body domination, the latter being the main tool for proving quantitative matrix weighted estimates for vector-valued functions. Let us briefly recall the history of each of the involved areas.

Sparse domination has become a basic tool in the theory of weighted norm inequalities. Recall that, for $\eta\in(0,1]$, a family $\calS$ of cubes in $\R^d$ is called \emph{$\eta$-sparse} if one can assign to each $Q\in\calS$ a measurable subset $E_Q\subseteq Q$ with $\abs{E_Q}\geq\eta\abs{Q}$ in such a way that the sets $E_Q$, $Q\in\calS$, are pairwise disjoint. Given exponents $r,s\in[1,\infty)$, a bilinear form $\Lambda$ acting on pairs of functions in $L^{\infty}_c(\R^d)$ is said to satisfy an \emph{$(r,s)$-sparse bound} with constant $\Csp>0$ if there exists $\eta\in(0,1]$ such that to every pair $f,g\in L^{\infty}_c(\R^d)$ one can associate an $\eta$-sparse family of cubes $\calS$ such that
\begin{equation}\label{eq:intro bilinear sparse}
  \abs{\Lambda(f,g)}\leq\Csp\sum_{Q\in\calS}\abs{Q}\ave{f}_{r,Q}\ave{g}_{s,Q},\qquad\text{where}\quad\ave{f}_{r,Q}:=\Big(\frac{1}{\abs{Q}}\int_Q\abs{f(x)}^r\ud x\Big)^{\frac1r}.
\end{equation}
Starting from the proof of the $A_2$ theorem by Lerner \cite{Lerner2013}, bounds of the form \eqref{eq:intro bilinear sparse} have been obtained for a large number of operators, both inside and beyond the Calder\'on--Zygmund theory (see e.g.\ \cite{BFP2016,CDPO2018}). For a detailed account of these developments, we refer the reader to \cite{Pereyra2019}.

In the context of \emph{matrix weights}, that is, of weighted estimates for vector-valued functions where the weight takes values in the positive definite matrices, the bound \eqref{eq:intro bilinear sparse} is not directly useful, because the averages $\ave{f}_{r,Q}$ are computed from $\abs{f}$ and therefore do not retain the directions of the values of a vector-valued function. For this reason, Nazarov--Petermichl--Treil--Volberg \cite{NPTV2017} introduced what is nowadays called \emph{convex body domination}, in which the scalar averages in \eqref{eq:intro bilinear sparse} are replaced by the following convex subsets of $\C^n$:
\begin{equation*}
  \cb{\vec{f}}_{L^r(Q)}:=\Big\{\frac{1}{\abs{Q}}\int_Q\vec{f}(x)\varphi(x)\ud x\ :\ \Norm{\varphi}{L^{r'}(Q)}\leq 1\Big\}\subseteq\C^n,
\end{equation*}
where $\vec{f}\colon\R^d\to\C^n$ and $\Norm{\varphi}{L^{r'}(Q)}$ is the $L^{r'}$-norm of $\varphi$ with respect to the normalized Lebesgue measure on $Q$; the case $r=1$ is the one considered in \cite{NPTV2017}, and we refer the reader to \cite{Hytonen2024} for general $r$ and for a general framework. As mentioned in \cite{LL}, the question whether a sparse bound of the form \eqref{eq:intro bilinear sparse} automatically upgrades to a convex body sparse bound goes back to \cite{NPTV2017}, where a positive answer was conjectured. This conjecture was very recently confirmed by Laukkarinen--Lorist \cite{LL}. In order to state their result, we let a bilinear form $\Lambda$ act componentwise on pairs of functions $\vec{f}=(f_1,\ldots,f_n)$, $\vec{g}=(g_1,\ldots,g_n)$ in $L^{\infty}_c(\R^d;\C^n)$, that is, $\Lambda(\vec{f},\vec{g}):=\sum_{k=1}^{n}\Lambda(f_k,g_k)$, and for bounded sets $K,L\subseteq\C^n$ we write $K\cdot L:=\sup\{\abs{u\cdot v}:u\in K,\ v\in L\}$, where $u\cdot v:=\sum_{k=1}^{n}u_kv_k$.

\begin{theorem}[\cite{LL}, Theorem A]\label{thm:LL}
Let $r,s\in[1,\infty)$ with $\frac1r+\frac1s>1$ and let $\Lambda\colon L^{\infty}_c(\R^d)\times L^{\infty}_c(\R^d)\to\C$ be a bilinear form. Suppose that there are constants $\Csp>0$ and $\eta\in(0,1]$ such that for all $f,g\in L^{\infty}_c(\R^d)$ there is an $\eta$-sparse family of cubes $\calS$ for which \eqref{eq:intro bilinear sparse} holds. Then, for every positive integer $n$ and all $\vec{f},\vec{g}\in L^{\infty}_c(\R^d;\C^n)$, there exists a $\frac{1}{2\cdot3^d}$-sparse family of cubes $\calS$ for which
\begin{equation*}
  \abs{\Lambda(\vec{f},\vec{g})}\lesssim n^{1+\frac1r+\frac1s}\,\eta^{-1}\,\Csp\sum_{Q\in\calS}\abs{Q}\,\cb{\vec{f}}_{L^r(Q)}\cdot\cb{\vec{g}}_{L^s(Q)},
\end{equation*}
where the implicit constant depends only on $d$, $r$ and $s$.
\end{theorem}

On the other hand, over the last few years the extension of the theory of matrix weights to the \emph{multilinear} setting has drawn the attention of several authors. In particular, a theory of multilinear matrix weights was recently developed by the first named author and Nieraeth \cite{KN}. In that work, the extension $\widetilde{T}$ of an $m$-linear operator $T$ acts on functions $\vec{f}_j\colon\R^d\to\C^{n_j}$, $j=1,\ldots,m$, and it is obtained by applying $T$ to one component of each of the functions $\vec{f}_j$, for every choice of these components. The function $\widetilde{T}(\vec{f}_1,\ldots,\vec{f}_m)$ takes values in the tensor product $\bigotimes_{j=1}^{m}\C^{n_j}$, and the role of the convex bodies is played by the smallest closed, convex and symmetric sets $\calK\big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^1(Q)}\big)$ containing the tensor products $u_1\otimes\cdots\otimes u_m$ with $u_j\in\cb{\vec{f}_j}_{L^1(Q)}$, $j=1,\ldots,m$ (see below for the precise definition). For multilinear Calder\'on--Zygmund operators, a pointwise domination by such convex bodies was established in \cite{KN}; the proof given there adapts the scalar sparse domination argument for these operators to vector-valued functions.

\textbf{Main results.} Motivated by the aforementioned works, in this paper we show that, also in the multilinear setting, no operator-specific argument is needed: \emph{multilinear sparse domination implies multilinear convex body domination}. To be able to formulate our main result we begin by gathering below some notation (see Section \ref{sec:prelim} for a detailed description of the definitions and notation used). Let $m\geq 1$ be an integer, and let $\Lambda\colon(L^{\infty}_c(\R^d))^{m+1}\to\C$ be an $(m+1)$-linear form. Given positive integers $n_1,\ldots,n_m$, we denote by $(e_k)_{k=1}^{n_j}$ the standard basis of $\C^{n_j}$, and we write the functions $\vec{f}_j\in L^{\infty}_c(\R^d;\C^{n_j})$ and $\vec{g}\in L^{\infty}_c\big(\R^d;\bigotimes_{j=1}^{m}\C^{n_j}\big)$ as
\begin{equation*}
  \vec{f}_j=\sum_{k=1}^{n_j}f_{j,k}\,e_k,\quad j=1,\ldots,m,\qquad \vec{g}=\sum_{k_1=1}^{n_1}\cdots\sum_{k_m=1}^{n_m}g_{k_1,\ldots,k_m}\,e_{k_1}\otimes\cdots\otimes e_{k_m}.
\end{equation*}
We then define
\begin{equation}\label{eq:intro extension}
  \Lambda(\vec{f}_1,\ldots,\vec{f}_m,\vec{g}):=\sum_{k_1=1}^{n_1}\cdots\sum_{k_m=1}^{n_m}\Lambda(f_{1,k_1},\ldots,f_{m,k_m},g_{k_1,\ldots,k_m}).
\end{equation}
For compact, convex and symmetric sets $K_j\subseteq\C^{n_j}$, we denote by $\calK\big(\bigotimes_{j=1}^{m}K_j\big)$ the smallest closed, convex and symmetric subset of $\bigotimes_{j=1}^{m}\C^{n_j}$ containing all the vectors $u_1\otimes\cdots\otimes u_m$ with $u_j\in K_j$, $j=1,\ldots,m$. Finally, for bounded subsets $K,L$ of $\bigotimes_{j=1}^{m}\C^{n_j}\cong\C^{n_1\cdots n_m}$ we write
\begin{equation*}
  K\cdot L:=\sup\{\abs{u\cdot v}\ :\ u\in K,\ v\in L\},
\end{equation*}
where $u\cdot v$ is the bilinear dot product with respect to the basis $\{e_{k_1}\otimes\cdots\otimes e_{k_m}\}$. Lastly, in analogy with the bilinear case, given exponents $r_1,\ldots,r_m,s\in[1,\infty)$, we say that $\Lambda$ satisfies an \emph{$(r_1,\ldots,r_m,s)$-sparse bound} with constant $\Csp>0$ if there exists $\eta\in(0,1]$ such that to every choice of $f_1,\ldots,f_m,g\in L^{\infty}_c(\R^d)$ one can associate an $\eta$-sparse family of cubes $\calS$ for which the estimate \eqref{eq:main hypothesis} below holds. Our main result is the following multilinear version of Theorem \ref{thm:LL}:

\begin{theorem}\label{thm:main}
Let $m\geq 1$ and let $r_1,\ldots,r_m,s\in[1,\infty)$ with
\begin{equation*}
  \sum_{j=1}^{m}\frac{1}{r_j}+\frac1s>1.
\end{equation*}
Let $\Lambda\colon(L^{\infty}_c(\R^d))^{m+1}\to\C$ be an $(m+1)$-linear form. Assume that there exist constants $\Csp>0$ and $\eta\in(0,1]$ with the following property: for all $f_1,\ldots,f_m,g\in L^{\infty}_c(\R^d)$ one can find an $\eta$-sparse family of cubes $\calS$ such that
\begin{equation}\label{eq:main hypothesis}
  \abs{\Lambda(f_1,\ldots,f_m,g)}\leq\Csp\sum_{Q\in\calS}\abs{Q}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,Q}\Big)\ave{g}_{s,Q}.
\end{equation}
Then, for all positive integers $n_1,\ldots,n_m$, all $\vec{f}_j\in L^{\infty}_c(\R^d;\C^{n_j})$, $j=1,\ldots,m$, and all $\vec{g}\in L^{\infty}_c\big(\R^d;\bigotimes_{j=1}^{m}\C^{n_j}\big)$, there exists a $\frac{1}{2\cdot 3^d}$-sparse family of cubes $\calS$ such that
\begin{equation}\label{eq:main conclusion}
  \abs{\Lambda(\vec{f}_1,\ldots,\vec{f}_m,\vec{g})}\lesssim\ n\,N^{\frac1r+\frac1s}\,\eta^{-1}\,\Csp\sum_{Q\in\calS}\abs{Q}\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(Q)}\Big)\cdot\cb{\vec{g}}_{L^{s}(Q)},
\end{equation}
where
\begin{equation*}
  \frac1r:=\sum_{j=1}^{m}\frac{1}{r_j},\qquad n:=\prod_{j=1}^{m}n_j,\qquad N:=n+\sum_{j=1}^{m}n_j,
\end{equation*}
and the implicit constant depends only on $d,m,r_1,\ldots,r_m$ and $s$.
\end{theorem}

\begin{remark}\label{rem:main}
(1) For $m=1$, Theorem \ref{thm:main} recovers Theorem \ref{thm:LL}, with the same dependence $n^{1+\frac1r+\frac1s}$ on the dimension $n=n_1$ of the target space, up to a numerical factor. In particular, the case $m=1$ is covered by our arguments and does not need to be treated separately.

(2) The proof of Theorem \ref{thm:main} shows a bit more: if $\calD$ is \emph{any} dyadic lattice in $\R^d$, then the family $\calS$ in \eqref{eq:main conclusion} can be taken to be of the form $\calS=\{3P:P\in\calS'\}$, where $\calS'\subseteq\calD$ is $\frac12$-sparse; see Theorem \ref{thm:main nondyadic} below. Moreover, if the sparse families in the assumption \eqref{eq:main hypothesis} are contained in a fixed dyadic lattice $\calD$, then the sparse family in the conclusion can be taken to be a $\frac12$-sparse subfamily of the same lattice $\calD$, and the implicit constant can be taken independent of the dimension $d$; see Theorem \ref{thm:main dyadic} below. Indeed, the only dependence on $d$ of the constant in Theorem \ref{thm:main dyadic} is through $c_\gamma=(1-2^{-\gamma})^{-1}$ with $\gamma=d\big(\frac1r+\frac1s-1\big)$, and, since $d\geq1$, we have $c_\gamma\leq\big(1-2^{-(\frac1r+\frac1s-1)}\big)^{-1}$.

(3) The condition $\frac1r+\frac1s>1$ is the natural one for weighted estimates: if \eqref{eq:main hypothesis} holds, then $\Lambda$ extends to a bounded form on $L^{p_1}(\R^d)\times\cdots\times L^{p_{m+1}}(\R^d)$ whenever $p_1,\ldots,p_{m+1}\in(1,\infty)$ satisfy $p_j>r_j$, $j=1,\ldots,m$, $p_{m+1}>s$ and $\sum_{j=1}^{m+1}\frac{1}{p_j}=1$, and such exponents exist precisely when $\frac1r+\frac1s>1$; see Lemma \ref{lem:continuity} below.
\end{remark}

Having stated our main result, we now explain its meaning for operators. Let $T$ be an $m$-linear operator which maps $(L^{\infty}_c(\R^d))^{m}$ into $L^1_{\mathrm{loc}}(\R^d)$, and let $\widetilde{T}$ be its extension to vector-valued functions from \cite{KN}, namely
\begin{equation*}
  \widetilde{T}(\vec{f}_1,\ldots,\vec{f}_m):=\sum_{k_1=1}^{n_1}\cdots\sum_{k_m=1}^{n_m}T(f_{1,k_1},\ldots,f_{m,k_m})\,e_{k_1}\otimes\cdots\otimes e_{k_m}.
\end{equation*}
Then the $(m+1)$-linear form $\Lambda_T(f_1,\ldots,f_m,g):=\int_{\R^d}T(f_1,\ldots,f_m)g\ud x$ satisfies
\begin{equation*}
  \Lambda_T(\vec{f}_1,\ldots,\vec{f}_m,\vec{g})=\int_{\R^d}\widetilde{T}(\vec{f}_1,\ldots,\vec{f}_m)(x)\cdot\vec{g}(x)\ud x.
\end{equation*}
Thus, we obtain the following consequence of Theorem \ref{thm:main}:

\begin{corollary}\label{cor:operators}
Let $m\geq 1$ and let $r_1,\ldots,r_m,s\in[1,\infty)$ with $\sum_{j=1}^{m}\frac{1}{r_j}+\frac1s>1$. Let $T$ be an $m$-linear operator which maps $(L^{\infty}_c(\R^d))^{m}$ into $L^1_{\mathrm{loc}}(\R^d)$. Assume that there exist constants $\Csp>0$ and $\eta\in(0,1]$ with the following property: for all $f_1,\ldots,f_m,g\in L^{\infty}_c(\R^d)$ one can find an $\eta$-sparse family of cubes $\calS$ such that
\begin{equation*}
  \Big|\int_{\R^d}T(f_1,\ldots,f_m)(x)g(x)\ud x\Big|\leq\Csp\sum_{Q\in\calS}\abs{Q}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,Q}\Big)\ave{g}_{s,Q}.
\end{equation*}
Then, for all positive integers $n_1,\ldots,n_m$, all $\vec{f}_j\in L^{\infty}_c(\R^d;\C^{n_j})$, $j=1,\ldots,m$, and all $\vec{g}\in L^{\infty}_c\big(\R^d;\bigotimes_{j=1}^{m}\C^{n_j}\big)$, there exists a $\frac{1}{2\cdot 3^d}$-sparse family of cubes $\calS$ such that
\begin{equation*}
  \Big|\int_{\R^d}\widetilde{T}(\vec{f}_1,\ldots,\vec{f}_m)(x)\cdot\vec{g}(x)\ud x\Big|\lesssim\ n\,N^{\frac1r+\frac1s}\,\eta^{-1}\,\Csp\sum_{Q\in\calS}\abs{Q}\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(Q)}\Big)\cdot\cb{\vec{g}}_{L^{s}(Q)},
\end{equation*}
where $r$, $n$, $N$ and the implicit constant are as in Theorem \ref{thm:main}.
\end{corollary}

\begin{remark}
If one prefers to pair $\widetilde{T}(\vec{f}_1,\ldots,\vec{f}_m)$ with $\vec{g}$ by means of the sesquilinear inner product $\langle u,v\rangle=u\cdot\overline{v}$ of $\bigotimes_{j=1}^{m}\C^{n_j}$, it suffices to apply Corollary \ref{cor:operators} with $\overline{\vec{g}}$ in place of $\vec{g}$ and to observe that $\cb{\overline{\vec{g}}}_{L^s(Q)}=\{\overline{v}:v\in\cb{\vec{g}}_{L^s(Q)}\}$; compare with \cite[Remark 3.5]{LL}.
\end{remark}

Corollary \ref{cor:operators} applies in particular with $r_1=\cdots=r_m=s=1$ to all operators admitting a sparse domination by the usual multilinear sparse forms, such as the multilinear Calder\'on--Zygmund operators. In that case, it provides an alternative approach to the convex body domination of \cite{KN}, in its dual form. On the other hand, the main advantage of Theorem \ref{thm:main} is that it also covers the ``limited range'' case of exponents $r_j,s>1$, which occurs for operators beyond the Calder\'on--Zygmund theory; see e.g.\ \cite{CDPO2018}.

\textbf{Commutators.} As an application of Theorem \ref{thm:main}, we obtain sparse domination for iterated commutators of multilinear forms. Indeed, as in the linear case, a convex body sparse bound can be converted into a sparse bound for iterated commutators, in which the averages involve the oscillations of the symbols; compare with \cite[Corollary B]{LL} and the references therein. In order to state our result, let $\Lambda\colon(L^{\infty}_c(\R^d))^{m+1}\to\C$ be an $(m+1)$-linear form, let $\vec{b}=(b_1,\ldots,b_m)$ with $b_i\in L^{\infty}_{\mathrm{loc}}(\R^d)$, and let $\alpha=(\alpha_1,\ldots,\alpha_m)$ be a multi-index of non-negative integers. We define
\begin{equation}\label{eq:commutator form}
  \Lambda^{\alpha}_{\vec{b}}(f_1,\ldots,f_m,g):=\sum_{k_1=0}^{\alpha_1}\cdots\sum_{k_m=0}^{\alpha_m}\Big(\prod_{i=1}^{m}(-1)^{k_i}\binom{\alpha_i}{k_i}\Big)\Lambda\Big(b_1^{k_1}f_1,\ldots,b_m^{k_m}f_m,\prod_{i=1}^{m}b_i^{\alpha_i-k_i}\,g\Big).
\end{equation}
Equivalently, $\Lambda^{0}_{\vec{b}}=\Lambda$ and, denoting by $\mathbf{e}_i$ the multi-index whose $i$-th entry is equal to $1$ and all other entries are equal to $0$,
\begin{equation*}
  \Lambda^{\alpha+\mathbf{e}_i}_{\vec{b}}(f_1,\ldots,f_m,g)=\Lambda^{\alpha}_{\vec{b}}(f_1,\ldots,f_m,b_ig)-\Lambda^{\alpha}_{\vec{b}}(f_1,\ldots,b_if_i,\ldots,f_m,g),\qquad i=1,\ldots,m.
\end{equation*}
In the case where $\Lambda$ is the form $\Lambda_T$ associated with an $m$-linear operator $T$ as above, we have $\Lambda^{\alpha}_{\vec{b}}=\Lambda_{T^{\alpha}_{\vec{b}}}$, where $T^{\alpha}_{\vec{b}}$ is the iterated commutator obtained from $T$ by applying $\alpha_i$ times the operation
\begin{equation*}
  [b_i,T]_i(f_1,\ldots,f_m):=b_iT(f_1,\ldots,f_m)-T(f_1,\ldots,b_if_i,\ldots,f_m),
\end{equation*}
for each $i=1,\ldots,m$. The multilinear analogue of \cite[Corollary B]{LL} reads as follows:

\begin{corollary}\label{cor:commutators}
Let $m$, $r_1,\ldots,r_m,s$, $\Lambda$, $\Csp$ and $\eta$ be as in Theorem \ref{thm:main}. Then, for every multi-index $\alpha=(\alpha_1,\ldots,\alpha_m)$ of non-negative integers, all $b_1,\ldots,b_m\in L^{\infty}_{\mathrm{loc}}(\R^d)$ and all $f_1,\ldots,f_m,g\in L^{\infty}_c(\R^d)$, there exists a $\frac{1}{2\cdot 3^d}$-sparse family of cubes $\calS$ such that, for arbitrary constants $c_{i,Q}\in\C$, $i=1,\ldots,m$, $Q\in\calS$,
\begin{equation*}
\begin{split}
  &\abs{\Lambda^{\alpha}_{\vec{b}}(f_1,\ldots,f_m,g)}\\
  &\quad\lesssim\eta^{-1}\Csp\sum_{Q\in\calS}\abs{Q}\sum_{\sigma\subseteq\{1,\ldots,m\}}\Big(\prod_{i\in\sigma}\ave{(b_i-c_{i,Q})^{\alpha_i}f_i}_{r_i,Q}\Big)\Big(\prod_{i\notin\sigma}\ave{f_i}_{r_i,Q}\Big)\Big\langle\prod_{i\notin\sigma}(b_i-c_{i,Q})^{\alpha_i}\,g\Big\rangle_{s,Q},
\end{split}
\end{equation*}
where the implicit constant depends only on $d,m,r_1,\ldots,r_m,s$ and $\alpha$.
\end{corollary}

For $m=1$, Corollary \ref{cor:commutators} recovers \cite[Corollary B]{LL}. We emphasize that the sparse family in Corollary \ref{cor:commutators} does not depend on the choice of the constants $c_{i,Q}$.

\textbf{About the proof.} Let us briefly outline the main ingredients needed for the proof of Theorem \ref{thm:main}. We follow the strategy of \cite{LL}, which combines three ingredients: a reduction of the vector-valued problem to a scalar one via the Auerbach lemma, a stopping time argument, and a probabilistic step in which the bilinear form is averaged against the random multipliers $\ind_{G}+2\sum_{R}\theta_R\ind_R$ and $\ind_{G}+2\sum_{R}(1-\theta_R)\ind_R$, where $Q$ is the cube under consideration, $G$ is the complement in $Q$ of the union of the stopping cubes, $R$ runs over the stopping cubes and $(\theta_R)$ are independent Bernoulli random variables, that is, $\theta_R$ takes each of the values $0$ and $1$ with probability $\frac12$. The point of the latter is that the two multipliers never ``see'' the same stopping cube simultaneously, while in expectation they both look like the function $\ind_Q$.

In the $(m+1)$-linear setting this strategy does not carry over directly, and three new issues arise. First, we need $m+1$ random multipliers, and the natural requirement turns out to be the following: one needs random variables $\varepsilon^1,\ldots,\varepsilon^{m+1}$ such that
\begin{equation*}
  \E\Big[\prod_{i\in I}\varepsilon^i\Big]=1\quad\text{for all } I\subsetneq\{1,\ldots,m+1\},\qquad\text{and}\qquad\prod_{i=1}^{m+1}\varepsilon^i=0.
\end{equation*}
Of course, such random variables cannot be independent; however, it suffices that any $m$ of them are independent, and such random variables are constructed in Lemma \ref{lem:random variables} below by means of a parity constraint. For $m=1$ one can take $(\varepsilon^1,\varepsilon^2)=(2\theta,2(1-\theta))$, where $\theta$ is a Bernoulli random variable. Attaching an independent copy $(2\theta_R,2(1-\theta_R))$ of this pair to each stopping cube $R$, we recover exactly the coefficients of $\ind_R$ in the two multipliers of \cite{LL} above.

Second, we need a version of the Auerbach reduction which is compatible with the tensor product structure: the linear changes of variables applied to $\vec{f}_1,\ldots,\vec{f}_m$ must be compensated by a \emph{tensor product} of matrices acting on $\vec{g}$. This is the content of Lemma \ref{lem:Auerbach} below, and it explains the appearance of the convex hulls of tensor products of convex bodies in \eqref{eq:main conclusion}.

Third, for sparse families of arbitrary cubes the first $m$ functions are averaged over the dilated cubes $3R$, which may overlap even when the stopping cubes $R$ are pairwise disjoint. As in \cite{LL}, the corresponding random multipliers are then products of several random variables; in our setting, $m$ such products have to be handled simultaneously. We do this in Lemma \ref{lem:randomization nondyadic} below, by decomposing $3Q$ into the sets on which all these multipliers are constant, and we show that the above requirement on the random variables is again sufficient.

Lastly, we mention that Lemma \ref{lem:reduction} below, which allows us to pass from sparse families of arbitrary cubes to sparse families contained in a fixed dyadic lattice, produces directly a $\frac12$-sparse family. Its proof is self-contained and it relies on the level sets of a maximal function.

The remainder of this paper is organized as follows. Section \ref{sec:prelim} contains the notation and the preliminaries on convex bodies, tensor products and extensions of multilinear forms, as well as the proof of the multilinear Auerbach reduction. In Section \ref{sec:random}, we construct the random multipliers. Section \ref{sec:dyadic} is devoted to the proof of the version of Theorem \ref{thm:main} for sparse families contained in a fixed dyadic lattice. In Section \ref{sec:nondyadic}, we remove the restriction to a fixed dyadic lattice and we prove Theorem \ref{thm:main}. Lastly, in Section \ref{sec:commutators}, we prove Corollary \ref{cor:commutators}.

\textbf{Notation.} Throughout the paper, $d\geq 1$ denotes the dimension of the underlying space and $m\geq 1$ the number of the input functions of our forms. All cubes considered in this paper are axis-parallel cubes in $\R^d$. The side length of a cube $Q$ is denoted by $\ell(Q)$, and, for $\lambda>0$, we write $\lambda Q$ for the cube concentric with $Q$ whose side length is $\lambda\ell(Q)$. We denote by $L^{\infty}_c(\R^d;V)$ the space of bounded and compactly supported measurable functions with values in a finite-dimensional complex vector space $V$, and we write $L^{\infty}_c(\R^d):=L^{\infty}_c(\R^d;\C)$. For $p\in[1,\infty]$ we denote by $p'$ the conjugate exponent, $\frac1p+\frac{1}{p'}=1$. We write $A\lesssim B$ if $A\leq CB$ for some constant $C>0$ that depends only on parameters that are explicitly specified or regarded as fixed, and we indicate the dependence on such parameters by writing e.g.\ $A\lesssim_{d,m}B$.

\section{Preliminaries}\label{sec:prelim}

\subsection{Cubes, dyadic lattices and averages}\label{subsec:cubes}
Given a cube $Q$ and an integer $k\geq 0$, we divide $Q$ into $2^{kd}$ congruent subcubes of side length $2^{-k}\ell(Q)$, we denote the collection of these subcubes by $\calD_k(Q)$, and we let $\calD(Q):=\bigcup_{k=0}^{\infty}\calD_k(Q)$. Dyadic lattices are understood in the sense of Lerner--Nazarov \cite{LN2019}:

\begin{definition}\label{def:dyadic lattice}
A \emph{dyadic lattice} is a collection $\calD$ of cubes with the following three properties:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every $Q\in\calD$ we have $\calD(Q)\subseteq\calD$.
  \item Any two cubes $Q',Q''\in\calD$ have a common ancestor, that is, there exists $Q\in\calD$ such that $Q',Q''\in\calD(Q)$.
  \item For every compact set $K\subseteq\R^d$ there exists a cube $Q\in\calD$ with $K\subseteq Q$.
\end{enumerate}
\end{definition}

It follows from these properties that the set of the side lengths of the cubes of a dyadic lattice $\calD$ is of the form $\{2^k\ell_0:k\in\Z\}$, that the cubes of $\calD$ of a fixed side length tile $\R^d$, that any two cubes of $\calD$ are either nested or have disjoint interiors, and that every $Q\in\calD$ has a unique dyadic parent $\widehat{Q}\in\calD$, i.e.\ a cube with $Q\in\calD_1(\widehat{Q})$; see \cite{LN2019}. In order to avoid inessential technicalities, cubes are considered up to sets of measure zero; in particular, we say that two cubes are disjoint if their interiors are disjoint. Accordingly, all pointwise statements involving indicator functions of cubes, such as \eqref{eq:stopping nondyadic 1} and \eqref{eq:overlap} below, are understood to hold almost everywhere.

Let $Q$ be a cube. For $p\in[1,\infty)$, the space $L^p(Q)$ is always considered with the norm coming from the normalized Lebesgue measure on $Q$, namely
\begin{equation*}
  \Norm{f}{L^p(Q)}:=\ave{f}_{p,Q}:=\Big(\frac{1}{\abs{Q}}\int_Q\abs{f(x)}^p\ud x\Big)^{\frac1p},
\end{equation*}
and $L^{\infty}(Q)$ with the usual essential supremum norm. We use the notation $\Norm{f}{L^p(Q)}$ and $\ave{f}_{p,Q}$ also when $f$ is defined on a set larger than $Q$. We systematically identify functions on $Q$ with their extensions by zero to $\R^d$. For $p\in[1,\infty)$ we consider the maximal operators
\begin{equation*}
  M_pf(x):=\sup_{Q\ni x}\ave{f}_{p,Q},\qquad M_p^{\calD(Q_0)}f(x):=\sup_{\substack{Q\in\calD(Q_0)\\ Q\ni x}}\ave{f}_{p,Q},
\end{equation*}
where the first supremum is taken over all cubes $Q$ containing $x$. We recall that they satisfy the weak-type estimates
\begin{equation}\label{eq:weak type}
  \abs{\{M_pf>\lambda\}}\leq\frac{3^d}{\lambda^p}\int_{\R^d}\abs{f}^p\ud x,\qquad \abs{\{x\in Q_0:M_p^{\calD(Q_0)}f(x)>\lambda\}}\leq\frac{1}{\lambda^p}\int_{Q_0}\abs{f}^p\ud x,
\end{equation}
for all $\lambda>0$, and that $M_p$ is bounded on $L^q(\R^d)$ for all $q\in(p,\infty]$.

Throughout the paper, we fix exponents
\begin{equation}\label{eq:exponents}
  r_1,\ldots,r_m,s\in[1,\infty)\quad\text{with}\quad\frac1r+\frac1s>1,\qquad\text{where}\quad\frac1r:=\sum_{j=1}^{m}\frac{1}{r_j}.
\end{equation}

The next lemma makes precise the claim of Remark \ref{rem:main} (3) that a form satisfying a sparse bound is bounded on a product of Lebesgue spaces; for bilinear forms, this standard fact is recalled in \cite[Section 2]{LL}:

\begin{lemma}\label{lem:continuity}
Let $r_1,\ldots,r_m,s$ be as in \eqref{eq:exponents} and let $\Lambda\colon(L^{\infty}_c(\R^d))^{m+1}\to\C$ be an $(m+1)$-linear form satisfying the assumption \eqref{eq:main hypothesis} of Theorem \ref{thm:main}. Let $p_1,\ldots,p_{m+1}\in(1,\infty)$ be such that
\begin{equation}\label{eq:exponents p}
  p_j>r_j,\quad j=1,\ldots,m,\qquad p_{m+1}>s,\qquad\sum_{j=1}^{m+1}\frac{1}{p_j}=1.
\end{equation}
Then $\Lambda$ extends uniquely to a bounded $(m+1)$-linear form on $L^{p_1}(\R^d)\times\cdots\times L^{p_{m+1}}(\R^d)$. Moreover, exponents satisfying \eqref{eq:exponents p} always exist.
\end{lemma}

\begin{proof}
Fix $f_1,\ldots,f_m,g\in L^{\infty}_c(\R^d)$ and an $\eta$-sparse family $\calS$ for which \eqref{eq:main hypothesis} holds, and let $E_Q\subseteq Q$, $Q\in\calS$, be pairwise disjoint sets with $\abs{E_Q}\geq\eta\abs{Q}$. Since $E_Q\subseteq Q$, we have $\ave{f_j}_{r_j,Q}\leq M_{r_j}f_j(x)$ and $\ave{g}_{s,Q}\leq M_sg(x)$ for all $x\in E_Q$. Using also that $\abs{Q}\leq\eta^{-1}\abs{E_Q}$, H\"older's inequality with the exponents $p_1,\ldots,p_{m+1}$ and the boundedness of $M_{r_j}$ on $L^{p_j}(\R^d)$ and of $M_s$ on $L^{p_{m+1}}(\R^d)$, we obtain
\begin{equation*}
\begin{split}
  \abs{\Lambda(f_1,\ldots,f_m,g)}
  &\leq\Csp\,\eta^{-1}\sum_{Q\in\calS}\int_{E_Q}\Big(\prod_{j=1}^{m}M_{r_j}f_j\Big)M_sg\ud x
  \leq\Csp\,\eta^{-1}\int_{\R^d}\Big(\prod_{j=1}^{m}M_{r_j}f_j\Big)M_sg\ud x\\
  &\leq\Csp\,\eta^{-1}\Big(\prod_{j=1}^{m}\Norm{M_{r_j}f_j}{L^{p_j}(\R^d)}\Big)\Norm{M_sg}{L^{p_{m+1}}(\R^d)}\\
  &\lesssim\Csp\,\eta^{-1}\Big(\prod_{j=1}^{m}\Norm{f_j}{L^{p_j}(\R^d)}\Big)\Norm{g}{L^{p_{m+1}}(\R^d)}.
\end{split}
\end{equation*}
Since $L^{\infty}_c(\R^d)$ is dense in $L^{p}(\R^d)$ for all $p\in[1,\infty)$, the first claim follows. For the last claim, it suffices to take
\begin{equation*}
  \frac{1}{p_j}:=\frac{\rho}{r_j},\quad j=1,\ldots,m,\qquad\frac{1}{p_{m+1}}:=\frac{\rho}{s},\qquad\text{where}\quad\rho:=\Big(\frac1r+\frac1s\Big)^{-1}\in(0,1).\qedhere
\end{equation*}
\end{proof}

\subsection{Convex bodies}\label{subsec:convex bodies}
Let $X$ be a complex Banach space with dual space $X^*$, and let $n$ be a positive integer (in the applications below, $n$ will be either one of the $n_j$ or the product $\prod_{j=1}^{m}n_j$). For $\vec{x}=(x_1,\ldots,x_n)\in X^n$, $x^*\in X^*$, $a=(a_1,\ldots,a_n)\in\C^n$ and a matrix $A=(A_{kl})_{k,l=1}^{n}\in\C^{n\times n}$ we use the notation
\begin{equation*}
  \langle\vec{x},x^*\rangle:=(\langle x_k,x^*\rangle)_{k=1}^{n}\in\C^n,\qquad\vec{x}\cdot a:=\sum_{k=1}^{n}a_kx_k\in X,\qquad A\vec{x}:=\Big(\sum_{l=1}^{n}A_{kl}x_l\Big)_{k=1}^{n}\in X^n.
\end{equation*}
Moreover, for $a,b\in\C^n$ we write $a\cdot b:=\sum_{k=1}^{n}a_kb_k$ for the bilinear dot product, and we denote by $A^{\top}$ the transpose of the matrix $A$; if $A$ is invertible, we also write $A^{-\top}:=(A^{-1})^{\top}=(A^{\top})^{-1}$. Observe that
\begin{equation}\label{eq:algebra}
  \langle A\vec{x},x^*\rangle=A\langle\vec{x},x^*\rangle,\qquad\langle\vec{x},x^*\rangle\cdot a=\langle\vec{x}\cdot a,x^*\rangle,\qquad(A^{\top}\vec{x})\cdot a=\vec{x}\cdot(Aa).
\end{equation}
Following \cite{NPTV2017,Hytonen2024,LL}, we define the \emph{convex body} of $\vec{x}\in X^n$ by
\begin{equation*}
  \cb{\vec{x}}_X:=\{\langle\vec{x},x^*\rangle\ :\ x^*\in X^*,\ \Norm{x^*}{X^*}\leq1\}\subseteq\C^n.
\end{equation*}
The set $\cb{\vec{x}}_X$ is convex and \emph{symmetric}, in the sense that $\lambda u\in\cb{\vec{x}}_X$ for all $u\in\cb{\vec{x}}_X$ and all $\lambda\in\C$ with $\abs{\lambda}\leq1$. Moreover, it is compact, being the image of the weak$^*$-compact unit ball of $X^*$ under the weak$^*$-continuous map $x^*\mapsto\langle\vec{x},x^*\rangle$; see also \cite[Lemma 2.3]{Hytonen2024}.

We will be mainly concerned with the case $X=L^p(Q)$, where $Q$ is a cube and $p\in[1,\infty)$. Since the dual of $L^p(Q)$ is identified with $L^{p'}(Q)$ via the normalized pairing $\langle f,\varphi\rangle=\frac{1}{\abs{Q}}\int_Qf\varphi\ud x$, in this case we have, for $\vec{f}\in L^p(Q;\C^n)$,
\begin{equation}\label{eq:convex body Lp}
  \cb{\vec{f}}_{L^p(Q)}=\Big\{\frac{1}{\abs{Q}}\int_Q\vec{f}(x)\varphi(x)\ud x\ :\ \varphi\in L^{p'}(Q),\ \Norm{\varphi}{L^{p'}(Q)}\leq1\Big\},
\end{equation}
which is the definition given in the Introduction.

\subsection{Tensor products}\label{subsec:tensors}
Let $n_1,\ldots,n_m$ be arbitrary positive integers, which are considered to be fixed. From now on, unless otherwise stated, we set
\begin{equation*}
  n:=\prod_{j=1}^{m}n_j,\qquad\calI:=\prod_{j=1}^{m}\{1,\ldots,n_j\},
\end{equation*}
and we denote the elements of $\calI$ by $\bk=(k_1,\ldots,k_m)$. Denoting by $(e_k)_{k=1}^{n_j}$ the standard basis of $\C^{n_j}$, the vectors
\begin{equation*}
  e_{\bk}:=e_{k_1}\otimes\cdots\otimes e_{k_m},\qquad\bk\in\calI,
\end{equation*}
form a basis of the tensor product $\bigotimes_{j=1}^{m}\C^{n_j}$. We always identify $\bigotimes_{j=1}^{m}\C^{n_j}$ with $\C^{n}=\C^{\calI}$ by means of this basis. In particular, all the notation of Subsection \ref{subsec:convex bodies} applies to $\bigotimes_{j=1}^{m}\C^{n_j}$, with coordinates indexed by $\bk\in\calI$; for example, $u\cdot v=\sum_{\bk\in\calI}u_{\bk}v_{\bk}$. Observe that for $u_j,v_j\in\C^{n_j}$, $j=1,\ldots,m$, we have
\begin{equation}\label{eq:dot of tensors}
  \Big(\bigotimes_{j=1}^{m}u_j\Big)\cdot\Big(\bigotimes_{j=1}^{m}v_j\Big)=\prod_{j=1}^{m}u_j\cdot v_j.
\end{equation}
Given matrices $A_j\in\C^{n_j\times n_j}$, $j=1,\ldots,m$, we denote by $\bigotimes_{j=1}^{m}A_j$ the linear map on $\bigotimes_{j=1}^{m}\C^{n_j}$ which is uniquely determined by the identity
\begin{equation*}
  \Big(\bigotimes_{j=1}^{m}A_j\Big)\Big(\bigotimes_{j=1}^{m}u_j\Big)=\bigotimes_{j=1}^{m}A_ju_j\qquad\text{for all }u_j\in\C^{n_j},\ j=1,\ldots,m.
\end{equation*}
We recall that
\begin{equation}\label{eq:tensor of matrices}
  \Big(\bigotimes_{j=1}^{m}A_j\Big)\Big(\bigotimes_{j=1}^{m}B_j\Big)=\bigotimes_{j=1}^{m}A_jB_j,\qquad\Big(\bigotimes_{j=1}^{m}A_j\Big)^{\top}=\bigotimes_{j=1}^{m}A_j^{\top};
\end{equation}
for the first identity see e.g.\ \cite[Subsection 2.3]{KN}, and the second one follows from the fact that the $(\bk,\mathbf{l})$-entry of the matrix of $\bigotimes_{j=1}^{m}A_j$ with respect to the basis $(e_{\bk})_{\bk\in\calI}$ is the product of the $(k_j,l_j)$-entries of the matrices $A_j$, $j=1,\ldots,m$. In particular, if all the $A_j$ are invertible, then so is $\bigotimes_{j=1}^{m}A_j$, and its inverse is $\bigotimes_{j=1}^{m}A_j^{-1}$.

As in \cite{KN}, for a subset $S$ of $\bigotimes_{j=1}^{m}\C^{n_j}$ we denote by $\calK(S)$ the smallest closed, convex and symmetric subset of $\bigotimes_{j=1}^{m}\C^{n_j}$ containing $S$. For sets $K_j\subseteq\C^{n_j}$, $j=1,\ldots,m$, we write
\begin{equation*}
  \bigotimes_{j=1}^{m}K_j:=\Big\{\bigotimes_{j=1}^{m}u_j\ :\ u_j\in K_j,\ j=1,\ldots,m\Big\}.
\end{equation*}
Finally, for bounded subsets $K,L$ of $\bigotimes_{j=1}^{m}\C^{n_j}$ we define the non-negative number
\begin{equation*}
  K\cdot L:=\sup\{\abs{u\cdot v}\ :\ u\in K,\ v\in L\}.
\end{equation*}
The following simple observation shows that, as far as the quantity $K\cdot L$ is concerned, passing to the hull $\calK(\,\cdot\,)$ is harmless:

\begin{lemma}\label{lem:hull}
Let $S,L$ be bounded subsets of $\bigotimes_{j=1}^{m}\C^{n_j}$. Then $\calK(S)\cdot L=S\cdot L$.
\end{lemma}

\begin{proof}
Clearly $S\cdot L\leq\calK(S)\cdot L$. Conversely, the set
\begin{equation*}
  \widetilde{S}:=\Big\{u\in\bigotimes_{j=1}^{m}\C^{n_j}\ :\ \abs{u\cdot v}\leq S\cdot L\ \text{ for all }v\in L\Big\}
\end{equation*}
is closed, convex and symmetric, and it contains $S$. Hence $\calK(S)\subseteq\widetilde{S}$, which means that $\calK(S)\cdot L\leq S\cdot L$.
\end{proof}

\subsection{Extension of multilinear forms}\label{subsec:extension}
Let $X_1,\ldots,X_m,Y$ be complex Banach spaces (or just complex vector spaces) and let $\Lambda\colon X_1\times\cdots\times X_m\times Y\to\C$ be an $(m+1)$-linear form. For $\vec{x}_j\in X_j^{n_j}$, $j=1,\ldots,m$, and $\vec{y}=(y_{\bk})_{\bk\in\calI}\in Y^{n}$ we define
\begin{equation}\label{eq:extension}
  \Lambda(\vec{x}_1,\ldots,\vec{x}_m,\vec{y}):=\sum_{\bk\in\calI}\Lambda(\vec{x}_1\cdot e_{k_1},\ldots,\vec{x}_m\cdot e_{k_m},\vec{y}\cdot e_{\bk}).
\end{equation}
For $X_1=\cdots=X_m=Y=L^{\infty}_c(\R^d)$ this is precisely the extension \eqref{eq:intro extension}. The following lemma is the multilinear counterpart of the identity $\Lambda(A\vec{x},\vec{y})=\Lambda(\vec{x},A^{\top}\vec{y})$ from \cite{LL}:

\begin{lemma}\label{lem:invariance}
Let $\Lambda\colon X_1\times\cdots\times X_m\times Y\to\C$ be an $(m+1)$-linear form and let $A_j\in\C^{n_j\times n_j}$, $j=1,\ldots,m$. Then, for all $\vec{x}_j\in X_j^{n_j}$, $j=1,\ldots,m$, and all $\vec{y}\in Y^{n}$,
\begin{equation*}
  \Lambda(A_1\vec{x}_1,\ldots,A_m\vec{x}_m,\vec{y})=\Lambda\Big(\vec{x}_1,\ldots,\vec{x}_m,\Big(\bigotimes_{j=1}^{m}A_j\Big)^{\top}\vec{y}\Big).
\end{equation*}
In particular, when all the matrices $A_j$ are invertible, we have
\begin{equation*}
  \Lambda\Big(A_1\vec{x}_1,\ldots,A_m\vec{x}_m,\Big(\bigotimes_{j=1}^{m}A_j\Big)^{-\top}\vec{y}\Big)=\Lambda(\vec{x}_1,\ldots,\vec{x}_m,\vec{y}).
\end{equation*}
\end{lemma}

\begin{proof}
Write $A_j=(A^j_{kl})_{k,l=1}^{n_j}$ and $\vec{x}_j=(x_{j,l})_{l=1}^{n_j}$. By the multilinearity of $\Lambda$,
\begin{equation*}
\begin{split}
  \Lambda(A_1\vec{x}_1,\ldots,A_m\vec{x}_m,\vec{y})
  &=\sum_{\bk\in\calI}\Lambda\Big(\sum_{l_1=1}^{n_1}A^1_{k_1l_1}x_{1,l_1},\ldots,\sum_{l_m=1}^{n_m}A^m_{k_ml_m}x_{m,l_m},y_{\bk}\Big)\\
  &=\sum_{\mathbf{l}\in\calI}\Lambda\Big(x_{1,l_1},\ldots,x_{m,l_m},\sum_{\bk\in\calI}\Big(\prod_{j=1}^{m}A^j_{k_jl_j}\Big)y_{\bk}\Big).
\end{split}
\end{equation*}
Since $\prod_{j=1}^{m}A^j_{k_jl_j}$ is the $(\bk,\mathbf{l})$-entry of the matrix of $\bigotimes_{j=1}^{m}A_j$ with respect to the basis $(e_{\bk})_{\bk\in\calI}$, the last sum over $\bk$ is the $\mathbf{l}$-th component of $\big(\bigotimes_{j=1}^{m}A_j\big)^{\top}\vec{y}$. This proves the first identity. The second one follows from the first one applied to $\big(\bigotimes_{j=1}^{m}A_j\big)^{-\top}\vec{y}$ in place of $\vec{y}$.
\end{proof}

\subsection{The multilinear Auerbach reduction}\label{subsec:Auerbach}
The following lemma is the multilinear version of the Auerbach reduction \cite[Lemma 2.1]{LL}; see also \cite[Lemma 4.1]{Hytonen2024} for the John ellipsoid approach. It is the place where the tensor products of convex bodies enter the picture. Its proof relies on the classical Auerbach lemma (see e.g.\ \cite[Proposition 1.c.3]{LT1977}), which we recall with its short and well-known proof for the convenience of the reader:

\begin{lemma}[Auerbach lemma]\label{lem:Auerbach classical}
Let $(U,\Norm{\,\cdot\,}{U})$ be a complex normed space of finite dimension $D\geq1$. Then there exist $u_1,\ldots,u_D\in U$ and $u_1^*,\ldots,u_D^*\in U^*$ such that
\begin{equation*}
  u_k^*(u_l)=\delta_{kl}\qquad\text{and}\qquad\Norm{u_k}{U}=\Norm{u_k^*}{U^*}=1\qquad\text{for all }k,l=1,\ldots,D,
\end{equation*}
where $\delta_{kl}$ denotes the Kronecker delta. In particular, $(u_k)_{k=1}^{D}$ is a basis of $U$ and
\begin{equation*}
  u=\sum_{k=1}^{D}u_k^*(u)u_k\qquad\text{for all }u\in U.
\end{equation*}
\end{lemma}

\begin{proof}
Fix a basis $(v_k)_{k=1}^{D}$ of $U$. For $w_1,\ldots,w_D\in U$ we denote by $\Delta(w_1,\ldots,w_D)$ the determinant of the $D\times D$ matrix whose $l$-th column consists of the coordinates of $w_l$ with respect to the basis $(v_k)_{k=1}^{D}$. Then $\Delta$ is multilinear, alternating and continuous, and $\Delta(w_1,\ldots,w_D)\neq0$ if and only if $(w_k)_{k=1}^{D}$ is a basis of $U$. Since the closed unit ball $B_U$ of $U$ is compact, the function $\abs{\Delta}$ attains its maximum on $B_U^D$ at some point $(u_1,\ldots,u_D)\in B_U^D$, and this maximum is positive, because $\Delta\big(\frac{v_1}{\Norm{v_1}{U}},\ldots,\frac{v_D}{\Norm{v_D}{U}}\big)\neq0$. Thus, $(u_k)_{k=1}^{D}$ is a basis of $U$. Moreover, $\Norm{u_k}{U}=1$ for all $k=1,\ldots,D$, since otherwise replacing $u_k$ by $\frac{u_k}{\Norm{u_k}{U}}$ would increase the value of $\abs{\Delta}$.

For $k=1,\ldots,D$ we define
\begin{equation*}
  u_k^*(u):=\frac{\Delta(u_1,\ldots,u_{k-1},u,u_{k+1},\ldots,u_D)}{\Delta(u_1,\ldots,u_D)},\qquad u\in U.
\end{equation*}
Then $u_k^*$ is linear, and $u_k^*(u_l)=\delta_{kl}$, because $\Delta$ is alternating. Furthermore, by the maximality of $\abs{\Delta(u_1,\ldots,u_D)}$ we have $\abs{u_k^*(u)}\leq1$ for all $u\in B_U$, that is, $\Norm{u_k^*}{U^*}\leq1$. Since $u_k^*(u_k)=1$ and $\Norm{u_k}{U}=1$, we conclude that $\Norm{u_k^*}{U^*}=1$. Lastly, the identity $u=\sum_{k=1}^{D}u_k^*(u)u_k$ holds for $u=u_l$, $l=1,\ldots,D$, and hence for all $u\in U$ by linearity. This concludes the proof.
\end{proof}

We can now state and prove the multilinear Auerbach reduction:

\begin{lemma}\label{lem:Auerbach}
Let $X_1,\ldots,X_m$ and $Y$ be complex Banach spaces, and let $\vec{x}_j\in X_j^{n_j}$, $j=1,\ldots,m$. Then there exist invertible matrices $A_j\in\C^{n_j\times n_j}$, $j=1,\ldots,m$, such that for all $\vec{y}\in Y^{n}$, defining
\begin{equation*}
  x'_{j,k}:=(A_j\vec{x}_j)\cdot e_k,\quad k=1,\ldots,n_j,\ j=1,\ldots,m,\qquad y'_{\bk}:=\Big(\Big(\bigotimes_{j=1}^{m}A_j\Big)^{-\top}\vec{y}\Big)\cdot e_{\bk},\quad\bk\in\calI,
\end{equation*}
we have
\begin{equation*}
  \sum_{\bk\in\calI}\Big(\prod_{j=1}^{m}\Norm{x'_{j,k_j}}{X_j}\Big)\Norm{y'_{\bk}}{Y}\leq n\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{x}_j}_{X_j}\Big)\cdot\cb{\vec{y}}_{Y}.
\end{equation*}
\end{lemma}

\begin{proof}
We adapt the argument of \cite[Lemma 2.1]{LL}, which we apply to each of the vectors $\vec{x}_j$ separately; the new point is to keep track of the tensor product structure in the variable $\vec{y}$. Fix $j\in\{1,\ldots,m\}$ and set $U_j:=\spn\cb{\vec{x}_j}_{X_j}\subseteq\C^{n_j}$ and $d_j:=\dim U_j\leq n_j$. Since $\cb{\vec{x}_j}_{X_j}$ is compact, convex and symmetric, its Minkowski functional
\begin{equation*}
  \Norm{u}{U_j}:=\inf\{\lambda>0:\lambda^{-1}u\in\cb{\vec{x}_j}_{X_j}\}
\end{equation*}
is a norm on $U_j$, whose closed unit ball is $\cb{\vec{x}_j}_{X_j}$. If $d_j\geq1$, we apply Lemma \ref{lem:Auerbach classical} to the normed space $(U_j,\Norm{\,\cdot\,}{U_j})$ and we obtain vectors $u_{j,k}\in U_j$ and functionals $u_{j,k}^*\in U_j^*$, $k=1,\ldots,d_j$, such that $u_{j,k}^*(u_{j,l})=\delta_{kl}$ and $\Norm{u_{j,k}}{U_j}=\Norm{u_{j,k}^*}{U_j^*}=1$ for all $k,l=1,\ldots,d_j$. Next, we choose vectors $u_{j,k}\in\C^{n_j}$, $k=d_j+1,\ldots,n_j$, in such a way that $(u_{j,k})_{k=1}^{n_j}$ is a basis of $\C^{n_j}$, and we let $A_j$ be the invertible matrix that maps this basis onto the standard basis, that is,
\begin{equation*}
  A_ju_{j,k}=e_k,\qquad k=1,\ldots,n_j.
\end{equation*}
(If $\vec{x}_j=0$, then $d_j=0$ and $A_j$ is simply any invertible matrix.)

Let $u\in U_j$. Since $u=\sum_{k=1}^{d_j}u_{j,k}^*(u)u_{j,k}$, we have $A_ju=\sum_{k=1}^{d_j}u_{j,k}^*(u)e_k$, that is,
\begin{equation*}
  (A_ju)\cdot e_k=u_{j,k}^*(u)\quad\text{for }k\leq d_j,\qquad(A_ju)\cdot e_k=0\quad\text{for }k>d_j.
\end{equation*}
Applying this to $u=\langle\vec{x}_j,x^*\rangle\in\cb{\vec{x}_j}_{X_j}$, where $x^*\in X_j^*$ with $\Norm{x^*}{X_j^*}\leq1$, and using \eqref{eq:algebra}, we obtain
\begin{equation}\label{eq:Auerbach x}
  \Norm{x'_{j,k}}{X_j}=\sup_{\Norm{x^*}{X_j^*}\leq1}\abs{(A_j\langle\vec{x}_j,x^*\rangle)\cdot e_k}=\sup_{\Norm{x^*}{X_j^*}\leq1}\abs{u_{j,k}^*(\langle\vec{x}_j,x^*\rangle)}\leq1\qquad\text{for }k\leq d_j,
\end{equation}
since $\Norm{u_{j,k}^*}{U_j^*}=1$ and $\Norm{\langle\vec{x}_j,x^*\rangle}{U_j}\leq1$, and
\begin{equation}\label{eq:Auerbach x zero}
  x'_{j,k}=0\qquad\text{for }k>d_j.
\end{equation}

Next, let $\vec{y}\in Y^n$ and $\bk\in\calI$. By \eqref{eq:algebra} and \eqref{eq:tensor of matrices} we have
\begin{equation*}
  y'_{\bk}=\vec{y}\cdot\Big(\Big(\bigotimes_{j=1}^{m}A_j\Big)^{-1}e_{\bk}\Big)=\vec{y}\cdot\Big(\bigotimes_{j=1}^{m}A_j^{-1}e_{k_j}\Big)=\vec{y}\cdot\Big(\bigotimes_{j=1}^{m}u_{j,k_j}\Big).
\end{equation*}
Suppose that $k_j\leq d_j$ for all $j=1,\ldots,m$. Then $u_{j,k_j}\in\cb{\vec{x}_j}_{X_j}$, because $\Norm{u_{j,k_j}}{U_j}=1$, and thus $\bigotimes_{j=1}^{m}u_{j,k_j}\in\bigotimes_{j=1}^{m}\cb{\vec{x}_j}_{X_j}$. Therefore, using \eqref{eq:algebra} once more,
\begin{equation}\label{eq:Auerbach y}
  \Norm{y'_{\bk}}{Y}=\sup_{\Norm{y^*}{Y^*}\leq1}\Big|\langle\vec{y},y^*\rangle\cdot\Big(\bigotimes_{j=1}^{m}u_{j,k_j}\Big)\Big|\leq\calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{x}_j}_{X_j}\Big)\cdot\cb{\vec{y}}_{Y}.
\end{equation}
Combining \eqref{eq:Auerbach x}, \eqref{eq:Auerbach x zero} and \eqref{eq:Auerbach y}, we conclude that
\begin{equation*}
  \sum_{\bk\in\calI}\Big(\prod_{j=1}^{m}\Norm{x'_{j,k_j}}{X_j}\Big)\Norm{y'_{\bk}}{Y}=\sum_{\substack{\bk\in\calI\\ k_j\leq d_j\ \forall j}}\Big(\prod_{j=1}^{m}\Norm{x'_{j,k_j}}{X_j}\Big)\Norm{y'_{\bk}}{Y}\leq\Big(\prod_{j=1}^{m}d_j\Big)\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{x}_j}_{X_j}\Big)\cdot\cb{\vec{y}}_{Y},
\end{equation*}
and the proof is complete, since $\prod_{j=1}^{m}d_j\leq n$.
\end{proof}

\section{Random multipliers}\label{sec:random}

In this section we construct the random multipliers that replace, in the multilinear setting, the pair of multipliers of \cite[Lemma 2.4]{LL}. We begin with the underlying random variables:

\begin{lemma}\label{lem:random variables}
Let $m\geq1$. There exist a (finite) probability space $(\Omega,\prob)$ and random variables $\varepsilon^1,\ldots,\varepsilon^{m+1}\colon\Omega\to\{0,2\}$ with the following properties:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item\label{it:rv mean} $\E[\varepsilon^i]=1$ for all $i=1,\ldots,m+1$;
  \item\label{it:rv indep} any $m$ of the random variables $\varepsilon^1,\ldots,\varepsilon^{m+1}$ are independent;
  \item\label{it:rv product} $\prod_{i=1}^{m+1}\varepsilon^i=0$ everywhere on $\Omega$.
\end{enumerate}
In particular,
\begin{equation}\label{eq:rv moments}
  \E\Big[\prod_{i\in I}\varepsilon^i\Big]=
  \begin{cases}
    1, & \text{if } I\subsetneq\{1,\ldots,m+1\},\\
    0, & \text{if } I=\{1,\ldots,m+1\},
  \end{cases}
\end{equation}
where the empty product is understood as $1$.
\end{lemma}

\begin{proof}
Let $\Omega:=\{0,1\}^m$ be equipped with the uniform probability measure $\prob$, and let $\theta_1,\ldots,\theta_m$ be the coordinate functions on $\Omega$. Thus, $\theta_1,\ldots,\theta_m$ are independent with $\prob(\theta_i=0)=\prob(\theta_i=1)=\frac12$. We define $\theta_{m+1}\colon\Omega\to\{0,1\}$ by the parity constraint
\begin{equation}\label{eq:parity}
  \theta_1+\cdots+\theta_m+\theta_{m+1}\equiv m\pmod 2,
\end{equation}
and we set $\varepsilon^i:=2\theta_i$ for $i=1,\ldots,m+1$.

We first check \ref{it:rv indep}. For the random variables $\varepsilon^1,\ldots,\varepsilon^m$ there is nothing to prove. Let now $i_0\in\{1,\ldots,m\}$. By \eqref{eq:parity}, the value of $\theta_{i_0}$ is determined by the values of $\theta_i$, $i\in\{1,\ldots,m+1\}\setminus\{i_0\}$. Hence the map
\begin{equation*}
  \Omega\to\{0,1\}^m,\qquad\omega\mapsto(\theta_i(\omega))_{i\in\{1,\ldots,m+1\}\setminus\{i_0\}},
\end{equation*}
is injective and thus bijective. Consequently, the random vector $(\theta_i)_{i\neq i_0}$ is uniformly distributed on $\{0,1\}^m$, which means precisely that the random variables $\theta_i$, $i\neq i_0$, are independent with $\prob(\theta_i=0)=\prob(\theta_i=1)=\frac12$. This proves \ref{it:rv indep}, and also \ref{it:rv mean}.

To see \ref{it:rv product}, note that $\prod_{i=1}^{m+1}\varepsilon^i(\omega)\neq0$ would mean that $\theta_i(\omega)=1$ for all $i=1,\ldots,m+1$, in which case $\theta_1(\omega)+\cdots+\theta_{m+1}(\omega)=m+1$, contradicting \eqref{eq:parity}.

Finally, \eqref{eq:rv moments} is immediate from \ref{it:rv mean}, \ref{it:rv indep} and \ref{it:rv product}.
\end{proof}

\begin{remark}
For $m=1$, the construction above gives $\varepsilon^1=2\theta_1$ and $\varepsilon^2=2(1-\theta_1)$, which are exactly the random coefficients used in \cite[Lemma 2.4]{LL}.
\end{remark}

In what follows, a \emph{random vector as in Lemma \ref{lem:random variables}} is a random vector $(\varepsilon^1,\ldots,\varepsilon^{m+1})$ with values in $\{0,2\}^{m+1}$ satisfying \ref{it:rv mean}, \ref{it:rv indep} and \ref{it:rv product} of Lemma \ref{lem:random variables}. The following lemma is the multilinear version of \cite[Lemma 2.4]{LL}:

\begin{lemma}\label{lem:randomization dyadic}
Let $p_1,\ldots,p_{m+1}\in(1,\infty)$ and let $\Lambda\colon L^{p_1}(\R^d)\times\cdots\times L^{p_{m+1}}(\R^d)\to\C$ be a bounded $(m+1)$-linear form. Consider a cube $Q$ and a collection $\calF_Q\subseteq\calD(Q)$ of pairwise disjoint cubes. To each $R\in\calF_Q$ we associate a random vector $(\varepsilon^1_R,\ldots,\varepsilon^{m+1}_R)$ as in Lemma \ref{lem:random variables}, in such a way that the random vectors associated with different cubes are independent. Set $G_Q:=Q\setminus\bigcup_{R\in\calF_Q}R$ and
\begin{equation*}
  \mu_i:=\ind_{G_Q}+\sum_{R\in\calF_Q}\varepsilon^i_R\ind_R,\qquad i=1,\ldots,m+1.
\end{equation*}
Then $0\leq\mu_i\leq2$, and for all $h_i\in L^{p_i}(Q)$, $i=1,\ldots,m+1$, we have
\begin{equation}\label{eq:randomization dyadic}
  \E\big[\Lambda(\mu_1h_1,\ldots,\mu_{m+1}h_{m+1})\big]=\Lambda(h_1,\ldots,h_{m+1})-\sum_{R\in\calF_Q}\Lambda(\ind_Rh_1,\ldots,\ind_Rh_{m+1}),
\end{equation}
where the series converges for any enumeration of $\calF_Q$. Lastly, for every realization of the random variables and every $R\in\calF_Q$, at least one of the functions $\mu_1,\ldots,\mu_{m+1}$ vanishes on $R$.
\end{lemma}

\begin{proof}
The bound $0\leq\mu_i\leq2$ is clear, and the last assertion follows from property \ref{it:rv product} of Lemma \ref{lem:random variables}, since $\mu_i=\varepsilon^i_R$ on $R$. It remains to prove \eqref{eq:randomization dyadic}.

Assume first that $\calF_Q=\{R_1,\ldots,R_L\}$ is finite. Set $R_0:=G_Q$ and $\varepsilon^i_{R_0}:=1$, so that $\mu_ih_i=\sum_{l=0}^{L}\varepsilon^i_{R_l}\ind_{R_l}h_i$. By multilinearity,
\begin{equation*}
  \Lambda(\mu_1h_1,\ldots,\mu_{m+1}h_{m+1})=\sum_{l_1,\ldots,l_{m+1}=0}^{L}\Big(\prod_{i=1}^{m+1}\varepsilon^i_{R_{l_i}}\Big)\Lambda(\ind_{R_{l_1}}h_1,\ldots,\ind_{R_{l_{m+1}}}h_{m+1}).
\end{equation*}
Fix $(l_1,\ldots,l_{m+1})$ and set $I_l:=\{i:l_i=l\}$ for $l=1,\ldots,L$. Since the random vectors associated with different cubes are independent, \eqref{eq:rv moments} yields
\begin{equation*}
  \E\Big[\prod_{i=1}^{m+1}\varepsilon^i_{R_{l_i}}\Big]=\prod_{l=1}^{L}\E\Big[\prod_{i\in I_l}\varepsilon^i_{R_l}\Big]=
  \begin{cases}
    0, & \text{if } l_1=\cdots=l_{m+1}\geq1,\\
    1, & \text{otherwise}.
  \end{cases}
\end{equation*}
Therefore,
\begin{equation*}
\begin{split}
  \E\big[\Lambda(\mu_1h_1,\ldots,\mu_{m+1}h_{m+1})\big]
  &=\sum_{l_1,\ldots,l_{m+1}=0}^{L}\Lambda(\ind_{R_{l_1}}h_1,\ldots,\ind_{R_{l_{m+1}}}h_{m+1})\\
  &\qquad-\sum_{l=1}^{L}\Lambda(\ind_{R_l}h_1,\ldots,\ind_{R_l}h_{m+1})\\
  &=\Lambda(h_1,\ldots,h_{m+1})-\sum_{l=1}^{L}\Lambda(\ind_{R_l}h_1,\ldots,\ind_{R_l}h_{m+1}),
\end{split}
\end{equation*}
which is \eqref{eq:randomization dyadic}.

Assume now that $\calF_Q=\{R_1,R_2,\ldots\}$ is countably infinite. For $L\geq1$, let $\mu_i^L$ be the multipliers associated with the finite collection $\{R_1,\ldots,R_L\}$, i.e.\ $\mu_i^L:=\ind_{Q\setminus\bigcup_{l\leq L}R_l}+\sum_{l=1}^{L}\varepsilon^i_{R_l}\ind_{R_l}$. Then, for every realization of the random variables,
\begin{equation*}
  \abs{\mu_i^Lh_i-\mu_ih_i}\leq\ind_{\bigcup_{l>L}R_l}\abs{h_i}\xrightarrow[L\to\infty]{}0\quad\text{in }L^{p_i}(\R^d),
\end{equation*}
by dominated convergence. Since $\Lambda$ is bounded, it follows that $\Lambda(\mu_1^Lh_1,\ldots,\mu_{m+1}^Lh_{m+1})\to\Lambda(\mu_1h_1,\ldots,\mu_{m+1}h_{m+1})$ for every realization of the random variables. As these quantities are uniformly bounded by $2^{m+1}\Norm{\Lambda}{}\prod_{i=1}^{m+1}\Norm{h_i}{L^{p_i}(\R^d)}$, we may apply the dominated convergence theorem (on the probability space) together with the finite case to deduce that
\begin{equation*}
  \E\big[\Lambda(\mu_1h_1,\ldots,\mu_{m+1}h_{m+1})\big]=\Lambda(h_1,\ldots,h_{m+1})-\lim_{L\to\infty}\sum_{l=1}^{L}\Lambda(\ind_{R_l}h_1,\ldots,\ind_{R_l}h_{m+1}).
\end{equation*}
This concludes the proof.
\end{proof}

\section{Convex body domination in a fixed dyadic lattice}\label{sec:dyadic}

This section is devoted to the dyadic version of Theorem \ref{thm:main}, in which all sparse families are contained in a fixed dyadic lattice $\calD$. As in \cite[Section 2]{LL}, we treat this case first, since its proof is free of the geometric difficulties caused by arbitrary cubes. The general case is considered in Section \ref{sec:nondyadic}. Throughout this section, the exponents $r_1,\ldots,r_m,s$ are as in \eqref{eq:exponents}.

\subsection{The stopping cubes}
We begin by selecting the stopping cubes. This is done by the usual argument with maximal dyadic cubes, applied to finitely many functions at the same time; compare with \cite[Lemma 2.3]{LL}. The precise statement is the following:

\begin{lemma}\label{lem:stopping dyadic}
Let $Q$ be a cube, and let $\phi_1,\ldots,\phi_N$ be functions with $\phi_\nu\in L^{t_\nu}(Q)$ for some $t_\nu\in[1,\infty)$, $\nu=1,\ldots,N$. Then there exists a collection $\calF_Q\subseteq\calD(Q)$ of pairwise disjoint cubes such that
\begin{equation*}
  \sum_{R\in\calF_Q}\abs{R}\leq\frac12\abs{Q},
\end{equation*}
and if $P\in\calD(Q)$ is not contained in any $R\in\calF_Q$, then
\begin{equation*}
  \ave{\phi_\nu}_{t_\nu,P}\leq(2N)^{\frac{1}{t_\nu}}\ave{\phi_\nu}_{t_\nu,Q}\qquad\text{for all }\nu=1,\ldots,N.
\end{equation*}
\end{lemma}

\begin{proof}
Let $\calF_Q$ be the collection of the maximal cubes $R\in\calD(Q)$ such that
\begin{equation*}
  \ave{\phi_\nu}_{t_\nu,R}>(2N)^{\frac{1}{t_\nu}}\ave{\phi_\nu}_{t_\nu,Q}\qquad\text{for some }\nu\in\{1,\ldots,N\}.
\end{equation*}
By maximality, any two different cubes of $\calF_Q$ are disjoint, and the asserted estimate for the cubes $P\in\calD(Q)$ that are not contained in any $R\in\calF_Q$ holds by the definition of $\calF_Q$. Moreover,
\begin{equation*}
  \bigcup_{R\in\calF_Q}R=\bigcup_{\nu=1}^{N}\big\{x\in Q:M^{\calD(Q)}_{t_\nu}\phi_\nu(x)>(2N)^{\frac{1}{t_\nu}}\ave{\phi_\nu}_{t_\nu,Q}\big\},
\end{equation*}
and by the weak-type estimate \eqref{eq:weak type} each of the sets on the right has measure at most $\frac{1}{2N}\abs{Q}$. (If $\ave{\phi_\nu}_{t_\nu,Q}=0$, then the corresponding set is empty.) Since the cubes of $\calF_Q$ are pairwise disjoint, we conclude that $\sum_{R\in\calF_Q}\abs{R}\leq\frac12\abs{Q}$.
\end{proof}

\subsection{From local sparse domination to convex body domination}
The following theorem is the main step in the proof of the dyadic version of Theorem \ref{thm:main}, and it is the multilinear counterpart of \cite[Theorem 2.6]{LL}. Its hypothesis is a sparse bound for functions supported on a cube $Q\in\calD$, in which the family consists of cubes contained in $Q$ and has total measure at most a fixed multiple of $\abs{Q}$:

\begin{theorem}\label{thm:local dyadic}
Let $p_1,\ldots,p_{m+1}\in(1,\infty)$ with $\sum_{i=1}^{m+1}\frac{1}{p_i}=1$, and let $\Lambda\colon L^{p_1}(\R^d)\times\cdots\times L^{p_{m+1}}(\R^d)\to\C$ be a bounded $(m+1)$-linear form. Assume that there exist constants $C_0>0$ and $\Gamma\geq1$ with the following property: for each cube $Q\in\calD$ and each choice of $f_1,\ldots,f_m,g\in L^{\infty}(Q)$, one can find a family $\calS_Q\subseteq\calD(Q)$ with
\begin{equation}\label{eq:local hypothesis}
  \sum_{P\in\calS_Q}\abs{P}\leq\Gamma\abs{Q}\qquad\text{and}\qquad\abs{\Lambda(f_1,\ldots,f_m,g)}\leq C_0\sum_{P\in\calS_Q}\abs{P}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,P}\Big)\ave{g}_{s,P}.
\end{equation}
Then, for all $\vec{f}_j\in L^{\infty}_c(\R^d;\C^{n_j})$, $j=1,\ldots,m$, and all $\vec{g}\in L^{\infty}_c\big(\R^d;\bigotimes_{j=1}^{m}\C^{n_j}\big)$, there exists a $\frac12$-sparse family $\calS\subseteq\calD$ such that
\begin{equation*}
  \abs{\Lambda(\vec{f}_1,\ldots,\vec{f}_m,\vec{g})}\leq2^{m+1}\,n\,(2N)^{\frac1r+\frac1s}\,\Gamma\,C_0\sum_{P\in\calS}\abs{P}\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(P)}\Big)\cdot\cb{\vec{g}}_{L^{s}(P)},
\end{equation*}
where $n=\prod_{j=1}^{m}n_j$ and $N=n+\sum_{j=1}^{m}n_j$.
\end{theorem}

\begin{proof}
\emph{Step 1: the main estimate on a fixed cube.} Fix a cube $Q\in\calD$. We claim that there exists a collection $\calF_Q\subseteq\calD(Q)$ of pairwise disjoint cubes with $\sum_{R\in\calF_Q}\abs{R}\leq\frac12\abs{Q}$ such that
\begin{equation}\label{eq:main estimate dyadic}
\begin{split}
  &\Big|\Lambda(\ind_Q\vec{f}_1,\ldots,\ind_Q\vec{f}_m,\ind_Q\vec{g})-\sum_{R\in\calF_Q}\Lambda(\ind_R\vec{f}_1,\ldots,\ind_R\vec{f}_m,\ind_R\vec{g})\Big|\\
  &\qquad\leq2^{m+1}\,n\,(2N)^{\frac1r+\frac1s}\,\Gamma\,C_0\,\abs{Q}\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(Q)}\Big)\cdot\cb{\vec{g}}_{L^{s}(Q)}.
\end{split}
\end{equation}
To see this, let $A_1,\ldots,A_m$ be the invertible matrices of Lemma \ref{lem:Auerbach} applied with $X_j=L^{r_j}(Q)$, $Y=L^s(Q)$ and $\vec{x}_j=\vec{f}_j$ (restricted to $Q$), and define
\begin{equation*}
  \vec{f}_j^{\,Q}:=A_j\vec{f}_j,\quad j=1,\ldots,m,\qquad\vec{g}^{\,Q}:=\Big(\bigotimes_{j=1}^{m}A_j\Big)^{-\top}\vec{g},
\end{equation*}
with components $f^Q_{j,k}:=\vec{f}_j^{\,Q}\cdot e_k$ and $g^Q_{\bk}:=\vec{g}^{\,Q}\cdot e_{\bk}$. Thus, by Lemma \ref{lem:Auerbach} (applied with $\vec{y}=\vec{g}$),
\begin{equation}\label{eq:Auerbach applied dyadic}
  \sum_{\bk\in\calI}\Big(\prod_{j=1}^{m}\ave{f^Q_{j,k_j}}_{r_j,Q}\Big)\ave{g^Q_{\bk}}_{s,Q}\leq n\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(Q)}\Big)\cdot\cb{\vec{g}}_{L^{s}(Q)}.
\end{equation}
We apply Lemma \ref{lem:stopping dyadic} to the $N=\sum_{j=1}^{m}n_j+n$ functions
\begin{equation*}
  f^Q_{j,k}\in L^{r_j}(Q),\quad k=1,\ldots,n_j,\ j=1,\ldots,m,\qquad g^Q_{\bk}\in L^{s}(Q),\quad\bk\in\calI.
\end{equation*}
We denote by $\calF_Q$ the resulting collection of cubes, and by $\mu_1,\ldots,\mu_{m+1}$ the random multipliers that Lemma \ref{lem:randomization dyadic} associates with $\calF_Q$. Since the matrices $A_j$ are constant, multiplication by an indicator function commutes with the action of $A_j$ and of $\big(\bigotimes_{j=1}^{m}A_j\big)^{-\top}$. Hence, by Lemma \ref{lem:invariance} (applied to $\ind_Q\vec{f}_j,\ind_Q\vec{g}$ and to $\ind_R\vec{f}_j,\ind_R\vec{g}$, $R\in\calF_Q$), by the definition \eqref{eq:extension} of the extension, and by the identity \eqref{eq:randomization dyadic},
\begin{equation}\label{eq:randomization applied dyadic}
\begin{split}
  &\Lambda(\ind_Q\vec{f}_1,\ldots,\ind_Q\vec{f}_m,\ind_Q\vec{g})-\sum_{R\in\calF_Q}\Lambda(\ind_R\vec{f}_1,\ldots,\ind_R\vec{f}_m,\ind_R\vec{g})\\
  &\qquad=\sum_{\bk\in\calI}\Big[\Lambda(\ind_Qf^Q_{1,k_1},\ldots,\ind_Qf^Q_{m,k_m},\ind_Qg^Q_{\bk})-\sum_{R\in\calF_Q}\Lambda(\ind_Rf^Q_{1,k_1},\ldots,\ind_Rf^Q_{m,k_m},\ind_Rg^Q_{\bk})\Big]\\
  &\qquad=\sum_{\bk\in\calI}\E\big[\Lambda(\mu_1\ind_Qf^Q_{1,k_1},\ldots,\mu_m\ind_Qf^Q_{m,k_m},\mu_{m+1}\ind_Qg^Q_{\bk})\big].
\end{split}
\end{equation}
Fix $\bk\in\calI$ and a realization of the random variables. Since the functions $\mu_j\ind_Qf^Q_{j,k_j}$ and $\mu_{m+1}\ind_Qg^Q_{\bk}$ belong to $L^{\infty}(Q)$, we may use the hypothesis \eqref{eq:local hypothesis} to obtain a family $\calS_{Q}\subseteq\calD(Q)$ (depending on $\bk$ and on the realization) with $\sum_{P\in\calS_Q}\abs{P}\leq\Gamma\abs{Q}$ such that
\begin{equation*}
  \abs{\Lambda(\mu_1\ind_Qf^Q_{1,k_1},\ldots,\mu_m\ind_Qf^Q_{m,k_m},\mu_{m+1}\ind_Qg^Q_{\bk})}\leq C_0\sum_{P\in\calS_Q}\abs{P}\Big(\prod_{j=1}^{m}\ave{\mu_jf^Q_{j,k_j}}_{r_j,P}\Big)\ave{\mu_{m+1}g^Q_{\bk}}_{s,P}.
\end{equation*}
We distinguish two kinds of cubes $P\in\calS_Q$. If $P\subseteq R$ for some $R\in\calF_Q$, then one of the functions $\mu_1,\ldots,\mu_{m+1}$ vanishes on $P$ by the last assertion of Lemma \ref{lem:randomization dyadic}, and thus $P$ does not contribute to the sum. For all the remaining cubes $P\in\calS_Q$ we first use the bounds $0\leq\mu_i\leq2$, and then the second assertion of Lemma \ref{lem:stopping dyadic} together with $\sum_{P\in\calS_Q}\abs{P}\leq\Gamma\abs{Q}$. This gives
\begin{equation*}
\begin{split}
  \sum_{P\in\calS_Q}\abs{P}\Big(\prod_{j=1}^{m}\ave{\mu_jf^Q_{j,k_j}}_{r_j,P}\Big)\ave{\mu_{m+1}g^Q_{\bk}}_{s,P}
  &\leq2^{m+1}\sum_{\substack{P\in\calS_Q\\ P\not\subseteq R\ \forall R\in\calF_Q}}\abs{P}\Big(\prod_{j=1}^{m}\ave{f^Q_{j,k_j}}_{r_j,P}\Big)\ave{g^Q_{\bk}}_{s,P}\\
  &\leq2^{m+1}(2N)^{\frac1r+\frac1s}\,\Gamma\,\abs{Q}\Big(\prod_{j=1}^{m}\ave{f^Q_{j,k_j}}_{r_j,Q}\Big)\ave{g^Q_{\bk}}_{s,Q}.
\end{split}
\end{equation*}
The last expression does not involve the random variables. Therefore, for each $\bk\in\calI$, the absolute value of the corresponding expectation in \eqref{eq:randomization applied dyadic} is at most $C_0$ times this expression. Summing over $\bk\in\calI$ and using \eqref{eq:Auerbach applied dyadic}, we arrive at \eqref{eq:main estimate dyadic}.

\emph{Step 2: iteration.} By property (3) of Definition \ref{def:dyadic lattice}, the compact supports of $\vec{f}_1,\ldots,\vec{f}_m$ and $\vec{g}$ are contained in a single cube $Q_0\in\calD$, and hence
\begin{equation*}
  \Lambda(\vec{f}_1,\ldots,\vec{f}_m,\vec{g})=\Lambda(\ind_{Q_0}\vec{f}_1,\ldots,\ind_{Q_0}\vec{f}_m,\ind_{Q_0}\vec{g}).
\end{equation*}
We set $\calS_0:=\{Q_0\}$ and, recursively, $\calS_{K+1}:=\bigcup_{Q\in\calS_K}\calF_Q$ for $K\geq0$, where $\calF_Q$ is the collection of Step 1, and finally $\calS:=\bigcup_{K=0}^{\infty}\calS_K$. The family $\calS$ is $\frac12$-sparse: indeed, the sets $E_Q:=Q\setminus\bigcup_{R\in\calF_Q}R$, $Q\in\calS$, are pairwise disjoint and satisfy $\abs{E_Q}\geq\frac12\abs{Q}$. Moreover, an iteration of \eqref{eq:main estimate dyadic} shows that for every $K_0\geq1$,
\begin{equation}\label{eq:iteration dyadic}
\begin{split}
  \abs{\Lambda(\vec{f}_1,\ldots,\vec{f}_m,\vec{g})}
  &\leq2^{m+1}\,n\,(2N)^{\frac1r+\frac1s}\,\Gamma\,C_0\sum_{K=0}^{K_0-1}\sum_{Q\in\calS_K}\abs{Q}\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(Q)}\Big)\cdot\cb{\vec{g}}_{L^{s}(Q)}\\
  &\qquad+\sum_{R\in\calS_{K_0}}\abs{\Lambda(\ind_R\vec{f}_1,\ldots,\ind_R\vec{f}_m,\ind_R\vec{g})}.
\end{split}
\end{equation}
It remains to show that the last sum tends to zero as $K_0\to\infty$. By the boundedness of $\Lambda$ and since $\sum_{i=1}^{m+1}\frac{1}{p_i}=1$, for every cube $R$ and every $\bk\in\calI$ we have
\begin{equation*}
  \abs{\Lambda(\ind_Rf_{1,k_1},\ldots,\ind_Rf_{m,k_m},\ind_Rg_{\bk})}\leq\Norm{\Lambda}{}\Big(\prod_{j=1}^{m}\Norm{f_{j,k_j}}{L^{\infty}(\R^d)}\Big)\Norm{g_{\bk}}{L^{\infty}(\R^d)}\abs{R}.
\end{equation*}
Since $\sum_{R\in\calS_{K_0}}\abs{R}\leq2^{-K_0}\abs{Q_0}$, the last sum in \eqref{eq:iteration dyadic} is bounded by a constant multiple of $2^{-K_0}$. Letting $K_0\to\infty$ in \eqref{eq:iteration dyadic} concludes the proof.
\end{proof}

\subsection{From global to local sparse domination}
It remains to verify the hypothesis \eqref{eq:local hypothesis} of Theorem \ref{thm:local dyadic} for forms which satisfy a sparse bound with sparse families in $\calD$. Apart from Lemma \ref{lem:continuity}, this is the only place in the proof of Theorem \ref{thm:main dyadic} below where the condition $\frac1r+\frac1s>1$ is used, and the same computation is repeated in the proof of Theorem \ref{thm:main nondyadic}. The precise statement is the following proposition, which corresponds to \cite[Proposition 2.7]{LL} and in which we keep track of the constants:

\begin{proposition}\label{prop:localization dyadic}
Let $\Lambda\colon(L^{\infty}_c(\R^d))^{m+1}\to\C$ be an $(m+1)$-linear form. Assume that there exist constants $\Csp>0$ and $\eta\in(0,1]$ with the following property: for each choice of $f_1,\ldots,f_m,g\in L^{\infty}_c(\R^d)$, one can find an $\eta$-sparse family $\calS\subseteq\calD$ such that
\begin{equation}\label{eq:dyadic hypothesis}
  \abs{\Lambda(f_1,\ldots,f_m,g)}\leq\Csp\sum_{P\in\calS}\abs{P}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,P}\Big)\ave{g}_{s,P}.
\end{equation}
Then, given any $Q\in\calD$ and any $f_1,\ldots,f_m,g\in L^{\infty}(Q)$, one can find a family $\calS_Q\subseteq\calD(Q)$ with
\begin{equation*}
  \sum_{P\in\calS_Q}\abs{P}\leq\frac{2}{\eta}\abs{Q}\qquad\text{and}\qquad\abs{\Lambda(f_1,\ldots,f_m,g)}\leq c_{\gamma}\,\Csp\sum_{P\in\calS_Q}\abs{P}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,P}\Big)\ave{g}_{s,P},
\end{equation*}
where
\begin{equation*}
  \gamma:=d\Big(\frac1r+\frac1s-1\Big)>0\qquad\text{and}\qquad c_\gamma:=\frac{1}{1-2^{-\gamma}}.
\end{equation*}
\end{proposition}

\begin{proof}
Let $Q\in\calD$ and $f_1,\ldots,f_m,g\in L^{\infty}(Q)$. We regard these functions as elements of $L^{\infty}_c(\R^d)$ by setting them equal to zero outside $Q$, and we let $\calS\subseteq\calD$ be an $\eta$-sparse family for which \eqref{eq:dyadic hypothesis} holds. Let $P\in\calS$. Since $P,Q\in\calD$, one of the following holds: either $P$ and $Q$ are disjoint, in which case the corresponding summand in \eqref{eq:dyadic hypothesis} vanishes, or $P\subseteq Q$, or $P\supsetneq Q$. In the last case, let $\kappa\geq1$ be the integer such that $\ell(P)=2^{\kappa}\ell(Q)$. Since $f_1,\ldots,f_m$ and $g$ vanish outside $Q$, it follows that
\begin{equation*}
  \abs{P}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,P}\Big)\ave{g}_{s,P}=\Big(\frac{\abs{Q}}{\abs{P}}\Big)^{\frac1r+\frac1s-1}\abs{Q}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,Q}\Big)\ave{g}_{s,Q}=2^{-\kappa\gamma}\abs{Q}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,Q}\Big)\ave{g}_{s,Q}.
\end{equation*}
For each $\kappa\geq1$ there is only one cube $P\in\calD$ with $P\supsetneq Q$ and $\ell(P)=2^{\kappa}\ell(Q)$. Therefore,
\begin{equation*}
  \abs{\Lambda(f_1,\ldots,f_m,g)}\leq\Csp\sum_{\substack{P\in\calS\\ P\subseteq Q}}\abs{P}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,P}\Big)\ave{g}_{s,P}+\Csp\Big(\sum_{\kappa=1}^{\infty}2^{-\kappa\gamma}\Big)\abs{Q}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,Q}\Big)\ave{g}_{s,Q},
\end{equation*}
which gives the claimed bound with $\calS_Q:=\{P\in\calS:P\subseteq Q\}\cup\{Q\}$. Finally, denoting by $E_P$, $P\in\calS$, the pairwise disjoint sets associated with the sparse family $\calS$,
\begin{equation*}
  \sum_{P\in\calS_Q}\abs{P}\leq\abs{Q}+\eta^{-1}\sum_{\substack{P\in\calS\\ P\subseteq Q}}\abs{E_P}\leq(1+\eta^{-1})\abs{Q}\leq\frac{2}{\eta}\abs{Q}.\qedhere
\end{equation*}
\end{proof}

\subsection{The dyadic version of Theorem \ref{thm:main}}
We are now in a position to state and prove the dyadic version of Theorem \ref{thm:main}, which is the multilinear counterpart of \cite[Theorem 2.8]{LL}:

\begin{theorem}\label{thm:main dyadic}
Let $r_1,\ldots,r_m,s$ be as in \eqref{eq:exponents}, let $\calD$ be a dyadic lattice, and let $\Lambda$ be an $(m+1)$-linear form on $(L^{\infty}_c(\R^d))^{m+1}$. Assume that there exist constants $\Csp>0$ and $\eta\in(0,1]$ with the following property: for each choice of functions $f_1,\ldots,f_m,g\in L^{\infty}_c(\R^d)$, one can find an $\eta$-sparse family $\calS\subseteq\calD$ such that
\begin{equation*}
  \abs{\Lambda(f_1,\ldots,f_m,g)}\leq\Csp\sum_{P\in\calS}\abs{P}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,P}\Big)\ave{g}_{s,P}.
\end{equation*}
Then, for all $\vec{f}_j\in L^{\infty}_c(\R^d;\C^{n_j})$, $j=1,\ldots,m$, and all $\vec{g}\in L^{\infty}_c\big(\R^d;\bigotimes_{j=1}^{m}\C^{n_j}\big)$, there exists a $\frac12$-sparse family $\calS\subseteq\calD$ such that
\begin{equation*}
  \abs{\Lambda(\vec{f}_1,\ldots,\vec{f}_m,\vec{g})}\leq2^{m+2}\,c_\gamma\,n\,(2N)^{\frac1r+\frac1s}\,\eta^{-1}\,\Csp\sum_{P\in\calS}\abs{P}\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(P)}\Big)\cdot\cb{\vec{g}}_{L^{s}(P)},
\end{equation*}
where $n=\prod_{j=1}^{m}n_j$, $N=n+\sum_{j=1}^{m}n_j$ and $c_\gamma$ is the constant of Proposition \ref{prop:localization dyadic}.
\end{theorem}

\begin{proof}
By Lemma \ref{lem:continuity}, there are exponents $p_1,\ldots,p_{m+1}\in(1,\infty)$ with $\sum_{i=1}^{m+1}\frac{1}{p_i}=1$ such that $\Lambda$ extends to a bounded $(m+1)$-linear form on $L^{p_1}(\R^d)\times\cdots\times L^{p_{m+1}}(\R^d)$. By Proposition \ref{prop:localization dyadic}, this extension satisfies the assumptions of Theorem \ref{thm:local dyadic} with $C_0=c_\gamma\Csp$ and $\Gamma=2\eta^{-1}$. Thus, the claim follows from Theorem \ref{thm:local dyadic}.
\end{proof}

\section{Convex body domination over arbitrary cubes}\label{sec:nondyadic}

In this section we prove Theorem \ref{thm:main} in full generality, that is, for sparse families consisting of arbitrary cubes. We follow the strategy of \cite[Section 3]{LL}, which consists of two steps. In the first step, the cubes of the given sparse family are replaced by cubes $R$ of a fixed dyadic lattice $\calD$; after this replacement, the first $m$ functions are averaged over the dilated cubes $3R$, and only the last function is averaged over $R$ itself. In the second step, the arguments of Section \ref{sec:dyadic} are modified so that they apply to forms of this asymmetric type. Throughout this section, the exponents $r_1,\ldots,r_m,s$ are as in \eqref{eq:exponents} and $\calD$ is a fixed dyadic lattice.

\subsection{From arbitrary cubes to a fixed dyadic lattice}
The following lemma plays the role of \cite[Lemma 3.1]{LL} and, at the same time, allows us to replace the sparseness constant $\eta$ of the given family by $\frac12$ at the cost of a factor $\eta^{-1}$; the latter is achieved by a direct argument with the level sets of a maximal function (see Steps 2 and 3 of the proof below):

\begin{lemma}\label{lem:reduction}
Let $\calS$ be an $\eta$-sparse family of cubes and let $f_1,\ldots,f_m,g\in L^{\infty}_c(\R^d)$. Then one can find a $\frac12$-sparse family $\calT\subseteq\calD$ for which
\begin{equation*}
  \sum_{Q\in\calS}\abs{Q}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,Q}\Big)\ave{g}_{s,Q}\lesssim_{d,m}\eta^{-1}\sum_{R\in\calT}\abs{R}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,3R}\Big)\ave{g}_{s,R}.
\end{equation*}
\end{lemma}

\begin{proof}
For $R\in\calD$ we set
\begin{equation*}
  a_R:=\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,3R}\Big)\ave{g}_{s,R},
\end{equation*}
and we consider the maximal functions
\begin{equation*}
  \mathcal{M}(x):=\sup_{\substack{R\in\calD\\ R\ni x}}a_R,\qquad\mathcal{M}_3(x):=\sup_{\substack{R\in\calD\\ 3R\ni x}}a_R,\qquad x\in\R^d.
\end{equation*}
Since the functions $f_1,\ldots,f_m,g$ are bounded and compactly supported, we have
\begin{equation}\label{eq:decay}
  a_R\leq C\min\{1,\abs{R}^{-(\frac1r+\frac1s)}\}\qquad\text{for all }R\in\calD,
\end{equation}
where $C$ is a constant depending on these functions. We split the proof into three steps.

\emph{Step 1.} We show that
\begin{equation}\label{eq:reduction step 1}
  \sum_{Q\in\calS}\abs{Q}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,Q}\Big)\ave{g}_{s,Q}\leq6^{\frac dr}4^{\frac ds}\eta^{-1}\int_{\R^d}\mathcal{M}_3(x)\ud x.
\end{equation}
As in the proof of \cite[Lemma 3.1]{LL}, to each $Q\in\calS$ we associate the dyadic cubes of comparable size which meet $Q$. More precisely, we denote by $\mathcal{N}_Q$ the set of all $R\in\calD$ such that $\ell(Q)\leq\ell(R)<2\ell(Q)$ and $\abs{R\cap Q}>0$. The set $\mathcal{N}_Q$ has at most $2^d$ elements, their union contains $Q$ up to a set of measure zero, and each $R\in\mathcal{N}_Q$ satisfies $Q\subseteq3R$. Among the cubes of $\mathcal{N}_Q$ we select one, denoted by $R_Q$, for which the average of $g$ is the largest:
\begin{equation*}
  \ave{g}_{s,R_Q}=\max_{R\in\mathcal{N}_Q}\ave{g}_{s,R}.
\end{equation*}
The inclusion $Q\subseteq3R_Q$ and the bound $\abs{R}\leq2^d\abs{Q}$, valid for all $R\in\mathcal{N}_Q$, yield
\begin{equation*}
  \ave{f_j}_{r_j,Q}^{r_j}\leq\frac{\abs{3R_Q}}{\abs{Q}}\ave{f_j}_{r_j,3R_Q}^{r_j}\leq6^d\ave{f_j}_{r_j,3R_Q}^{r_j},\qquad\ave{g}_{s,Q}^s\leq\frac{1}{\abs{Q}}\sum_{R\in\mathcal{N}_Q}\int_R\abs{g}^s\ud x\leq4^d\ave{g}_{s,R_Q}^s.
\end{equation*}
Hence, if $E_Q$, $Q\in\calS$, are the pairwise disjoint sets associated with the sparse family $\calS$, then, using that $E_Q\subseteq Q\subseteq3R_Q$,
\begin{equation*}
  \abs{Q}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,Q}\Big)\ave{g}_{s,Q}\leq6^{\frac dr}4^{\frac ds}\eta^{-1}\abs{E_Q}a_{R_Q}\leq6^{\frac dr}4^{\frac ds}\eta^{-1}\int_{E_Q}\mathcal{M}_3(x)\ud x.
\end{equation*}
Summing over $Q\in\calS$ gives \eqref{eq:reduction step 1}.

\emph{Step 2.} We show that
\begin{equation}\label{eq:reduction step 2}
  \int_{\R^d}\mathcal{M}_3(x)\ud x\leq3^d\int_{\R^d}\mathcal{M}(x)\ud x.
\end{equation}
Fix $\lambda>0$. By \eqref{eq:decay}, every cube $R\in\calD$ with $a_R>\lambda$ is contained in a maximal cube of $\calD$ with this property. Denoting these maximal cubes by $(R_i)_i$, we see that the cubes $R_i$ are pairwise disjoint and that $\{\mathcal{M}>\lambda\}=\bigcup_iR_i$. Moreover, if $R\in\calD$ satisfies $a_R>\lambda$, then $R\subseteq R_i$ for some $i$ and thus $3R\subseteq3R_i$. Hence $\{\mathcal{M}_3>\lambda\}\subseteq\bigcup_i3R_i$ and
\begin{equation*}
  \abs{\{\mathcal{M}_3>\lambda\}}\leq3^d\sum_i\abs{R_i}=3^d\abs{\{\mathcal{M}>\lambda\}}.
\end{equation*}
Integrating over $\lambda\in(0,\infty)$ yields \eqref{eq:reduction step 2}.

\emph{Step 3.} We show that there exists a $\frac12$-sparse family $\calT\subseteq\calD$ such that
\begin{equation}\label{eq:reduction step 3}
  \int_{\R^d}\mathcal{M}(x)\ud x\leq\beta\sum_{R\in\calT}\abs{R}a_R,\qquad\text{where}\quad\beta:=\big(2^{d+1}9^d(m+1)\big)^{\frac1r+\frac1s}.
\end{equation}
Clearly, \eqref{eq:reduction step 1}, \eqref{eq:reduction step 2} and \eqref{eq:reduction step 3} together prove the lemma, since $\frac1r+\frac1s\leq m+1$.

For $k\in\Z$ let $U_k:=\{\mathcal{M}>\beta^k\}$ and let $\calT_k$ be the collection of the maximal cubes $R\in\calD$ with $a_R>\beta^k$; as in Step 2, the cubes of $\calT_k$ are pairwise disjoint and their union is $U_k$. We claim that
\begin{equation}\label{eq:reduction sparse}
  \abs{Q\cap U_{k+1}}\leq\frac12\abs{Q}\qquad\text{for all }Q\in\calT_k.
\end{equation}
Indeed, fix $Q\in\calT_k$ and let $\widehat{Q}$ be its dyadic parent. By the maximality of $Q$ we have $a_{\widehat{Q}}\leq \beta^k$. Since $3Q\subseteq3\widehat{Q}$ and $\abs{\widehat{Q}}=2^d\abs{Q}$, it follows that
\begin{equation}\label{eq:reduction parent}
  \beta^k<a_Q\leq2^{d(\frac1r+\frac1s)}a_{\widehat{Q}}\leq2^{d(\frac1r+\frac1s)}\beta^k.
\end{equation}
Let now $x\in Q\cap U_{k+1}$ be an interior point of $Q$. Then there is a cube $P\in\calD$ with $x\in P$ and $a_P>\beta^{k+1}$. As $a_P>\beta^k$, the cube $P$ is contained in some cube of $\calT_k$, which must be $Q$, since the cubes of $\calT_k$ have pairwise disjoint interiors and the interior of $P$ intersects the interior of $Q$. Thus $P\subseteq Q$ and $3P\subseteq3Q$, and therefore
\begin{equation*}
  \ave{f_j}_{r_j,3P}\leq M_{r_j}(\ind_{3Q}f_j)(x),\quad j=1,\ldots,m,\qquad\ave{g}_{s,P}\leq M_s(\ind_Qg)(x).
\end{equation*}
Setting $\tau:=2\cdot9^d(m+1)$, so that $\beta=(2^d\tau)^{\frac1r+\frac1s}$, we deduce from \eqref{eq:reduction parent} that
\begin{equation*}
  \Big(\prod_{j=1}^{m}M_{r_j}(\ind_{3Q}f_j)(x)\Big)M_s(\ind_Qg)(x)\geq a_P>\beta^{k+1}\geq\tau^{\frac1r+\frac1s}a_Q=\Big(\prod_{j=1}^{m}\tau^{\frac{1}{r_j}}\ave{f_j}_{r_j,3Q}\Big)\tau^{\frac1s}\ave{g}_{s,Q}.
\end{equation*}
Consequently, up to a set of measure zero (namely, the boundary of $Q$),
\begin{equation*}
  Q\cap U_{k+1}\subseteq\bigcup_{j=1}^{m}\big\{M_{r_j}(\ind_{3Q}f_j)>\tau^{\frac{1}{r_j}}\ave{f_j}_{r_j,3Q}\big\}\cup\big\{M_s(\ind_Qg)>\tau^{\frac1s}\ave{g}_{s,Q}\big\}.
\end{equation*}
(Note that all the averages on the right are positive, since $a_Q>0$.) By the weak-type estimate \eqref{eq:weak type}, each of the $m+1$ sets on the right has measure at most $3^d\tau^{-1}\abs{3Q}=\frac{1}{2(m+1)}\abs{Q}$. This proves \eqref{eq:reduction sparse}.

Finally, set $\calT:=\bigcup_{k\in\Z}\calT_k$. For $Q\in\calT$, the set of $k\in\Z$ with $Q\in\calT_k$ is bounded from above, since $a_Q>\beta^k$ for such $k$; we denote by $k(Q)$ its maximum and we set $E_Q:=Q\setminus U_{k(Q)+1}$. By \eqref{eq:reduction sparse} we have $\abs{E_Q}\geq\frac12\abs{Q}$. Moreover, the sets $E_Q$, $Q\in\calT$, are pairwise disjoint: if $Q\neq Q'$ and $k(Q)=k(Q')$, this follows from the disjointness of the cubes of $\calT_{k(Q)}$, while if $k(Q)<k(Q')$, then $E_{Q'}\subseteq Q'\subseteq U_{k(Q')}\subseteq U_{k(Q)+1}$, which is disjoint from $E_Q$. Thus $\calT$ is $\frac12$-sparse. Furthermore, by \eqref{eq:decay} we have $\{\mathcal{M}>0\}=\bigcup_{k\in\Z}(U_k\setminus U_{k+1})$, and so
\begin{equation*}
  \int_{\R^d}\mathcal{M}(x)\ud x\leq\sum_{k\in\Z}\beta^{k+1}\abs{U_k\setminus U_{k+1}}=\beta\sum_{k\in\Z}\sum_{Q\in\calT_k}\beta^k\abs{Q\setminus U_{k+1}}\leq\beta\sum_{Q\in\calT}a_Q\abs{E_Q},
\end{equation*}
where in the last step we used that for $Q\in\calT_k$ we have $\beta^k<a_Q$, and that $Q\setminus U_{k+1}=\emptyset$ unless $k=k(Q)$; indeed, if $k<k(Q)$, then $Q\subseteq U_{k(Q)}\subseteq U_{k+1}$. This proves \eqref{eq:reduction step 3} and completes the proof of the lemma.
\end{proof}

\subsection{The stopping cubes and the random multipliers in the asymmetric setting}
In this subsection we prove versions of Lemmas \ref{lem:stopping dyadic} and \ref{lem:randomization dyadic} which are adapted to the pairs of cubes $(3Q,Q)$; for the case of bilinear forms, see \cite[Lemmas 3.2 and 3.3]{LL}. The new feature is that the dilated cubes $3R$ may overlap even when the dyadic cubes $R$ are pairwise disjoint, and so we have to control this overlap. We begin with the stopping cubes:

\begin{lemma}\label{lem:stopping nondyadic}
Let $Q$ be a cube. Let $\phi_1,\ldots,\phi_{N_1}$ and $\psi_1,\ldots,\psi_{N_2}$ be functions with $\phi_\nu\in L^{t_\nu}(3Q)$ and $\psi_\nu\in L^{u_\nu}(Q)$ for some $t_\nu,u_\nu\in[1,\infty)$, and set $N:=N_1+N_2$. Then there exists a collection $\calF_Q\subseteq\calD(Q)$ of pairwise disjoint cubes such that
\begin{equation}\label{eq:stopping nondyadic 1}
  \sum_{R\in\calF_Q}\abs{R}\leq\frac12\abs{Q},\qquad\sum_{R\in\calF_Q}\ind_{3R}\leq2\cdot3^d,
\end{equation}
and if $P\in\calD(Q)$ is not contained in any $R\in\calF_Q$, then
\begin{equation}\label{eq:stopping nondyadic 2}
  \ave{\phi_\nu}_{t_\nu,3P}\leq(2\cdot27^dN)^{\frac{1}{t_\nu}}\ave{\phi_\nu}_{t_\nu,3Q},\qquad\ave{\psi_\nu}_{u_\nu,P}\leq(2\cdot81^dN)^{\frac{1}{u_\nu}}\ave{\psi_\nu}_{u_\nu,Q},
\end{equation}
for all admissible indices $\nu$.
\end{lemma}

\begin{proof}
Set $c_d:=2\cdot9^d$ and
\begin{equation*}
  \Theta_Q:=\bigcup_{\nu=1}^{N_1}\big\{M_{t_\nu}(\ind_{3Q}\phi_\nu)>(c_dN)^{\frac{1}{t_\nu}}\ave{\phi_\nu}_{t_\nu,3Q}\big\}\cup\bigcup_{\nu=1}^{N_2}\big\{M_{u_\nu}(\ind_{Q}\psi_\nu)>(c_dN)^{\frac{1}{u_\nu}}\ave{\psi_\nu}_{u_\nu,Q}\big\}.
\end{equation*}
By the weak-type estimate \eqref{eq:weak type}, each of the $N$ sets in this union has measure at most $\frac{3^d\abs{3Q}}{c_dN}=\frac{\abs{Q}}{2N}$, and thus $\abs{\Theta_Q}\leq\frac12\abs{Q}$. (If $\ave{\phi_\nu}_{t_\nu,3Q}=0$ or $\ave{\psi_\nu}_{u_\nu,Q}=0$, then the corresponding set is empty.) Following \cite[Lemma 3.2]{LL}, we define $\calF_Q$ as the collection of the cubes which are maximal, with respect to inclusion, among the cubes $R\in\calD(Q)$ with $9R\subseteq \Theta_Q$. These cubes are pairwise disjoint and each of them is contained in $\Theta_Q$. Therefore,
\begin{equation*}
  \sum_{R\in\calF_Q}\abs{R}\leq\abs{\Theta_Q}\leq\frac12\abs{Q}.
\end{equation*}
In particular, $Q\notin\calF_Q$.

Let now $P\in\calD(Q)$ be a cube not contained in any $R\in\calF_Q$. Then $9P\not\subseteq \Theta_Q$, since otherwise $P$ would be contained in a maximal cube $R\in\calD(Q)$ with $9R\subseteq \Theta_Q$. Pick $x\in9P\setminus \Theta_Q$. Since $3P\subseteq9P\cap3Q$ and $x\in9P$, we have
\begin{equation*}
  \ave{\phi_\nu}_{t_\nu,3P}^{t_\nu}\leq3^d\ave{\ind_{3Q}\phi_\nu}_{t_\nu,9P}^{t_\nu}\leq3^dM_{t_\nu}(\ind_{3Q}\phi_\nu)(x)^{t_\nu}\leq3^dc_dN\ave{\phi_\nu}_{t_\nu,3Q}^{t_\nu},
\end{equation*}
and similarly $\ave{\psi_\nu}_{u_\nu,P}^{u_\nu}\leq9^d\ave{\ind_Q\psi_\nu}_{u_\nu,9P}^{u_\nu}\leq9^dc_dN\ave{\psi_\nu}_{u_\nu,Q}^{u_\nu}$. This proves \eqref{eq:stopping nondyadic 2}.

We now turn to the second estimate in \eqref{eq:stopping nondyadic 1}, for which we adapt the counting argument from the proof of \cite[Lemma 3.2]{LL}. Fix $x\in\R^d$ which does not belong to the boundary of $3R$ for any $R\in\calD(Q)$ (the union of these boundaries has measure zero), and consider the collection $\calF_Q(x):=\{R\in\calF_Q:x\in3R\}$. Suppose that $R,R'\in\calF_Q(x)$ satisfy $\ell(R)\leq\frac14\ell(R')$, and let $\widehat{R}\in\calD(Q)$ be the dyadic parent of $R$ (recall that $R\neq Q$). Denoting by $c_P$ the center of a cube $P$ and by $\abs{\,\cdot\,}_\infty$ the $\ell^\infty$-norm on $\R^d$, for every $z\in9\widehat{R}$ we have
\begin{equation*}
\begin{split}
  \abs{z-c_{R'}}_\infty
  &\leq\abs{z-c_{\widehat{R}}}_\infty+\abs{c_{\widehat{R}}-c_R}_\infty+\abs{c_R-x}_\infty+\abs{x-c_{R'}}_\infty\\
  &\leq9\ell(R)+\frac12\ell(R)+\frac32\ell(R)+\frac32\ell(R')\leq\Big(\frac{11}{4}+\frac32\Big)\ell(R')\leq\frac92\ell(R').
\end{split}
\end{equation*}
Thus $9\widehat{R}\subseteq9R'\subseteq \Theta_Q$, which is impossible, since $R$ is maximal among the cubes $P\in\calD(Q)$ with $9P\subseteq \Theta_Q$. Consequently, at most two (consecutive) side lengths occur among the cubes in $\calF_Q(x)$. Moreover, for a given side length there are at most $3^d$ cubes $R\in\calD(Q)$ with $x\in3R$. This shows that $\calF_Q(x)$ has at most $2\cdot3^d$ elements.
\end{proof}

We now turn to the random multipliers associated with the pairs of cubes $(3Q,Q)$:

\begin{lemma}\label{lem:randomization nondyadic}
Let $p_1,\ldots,p_{m+1}\in(1,\infty)$ and let $\Lambda\colon L^{p_1}(\R^d)\times\cdots\times L^{p_{m+1}}(\R^d)\to\C$ be a bounded $(m+1)$-linear form. Let $Q$ be a cube and let $\calF_Q\subseteq\calD(Q)$ be a collection of pairwise disjoint cubes such that the dilated cubes $3R$, $R\in\calF_Q$, have bounded overlap in the sense that
\begin{equation}\label{eq:overlap}
  \sum_{R\in\calF_Q}\ind_{3R}\leq2\cdot3^d,
\end{equation}
and let $(\varepsilon^1_R,\ldots,\varepsilon^{m+1}_R)$, $R\in\calF_Q$, be independent random vectors as in Lemma \ref{lem:random variables}. Set $G_Q:=Q\setminus\bigcup_{R\in\calF_Q}R$ and
\begin{equation*}
  \mu_i(x):=\ind_{3Q}(x)\prod_{\substack{R\in\calF_Q\\ x\in3R}}\varepsilon^i_R,\quad i=1,\ldots,m,\qquad\mu_{m+1}:=\ind_{G_Q}+\sum_{R\in\calF_Q}\varepsilon^{m+1}_R\ind_R,
\end{equation*}
with the convention that a product over the empty set is equal to $1$. Then $0\leq\mu_i\leq2^{2\cdot3^d}$ almost everywhere for $i=1,\ldots,m$, $0\leq\mu_{m+1}\leq2$, and for all $h_i\in L^{p_i}(3Q)$, $i=1,\ldots,m$, and $h_{m+1}\in L^{p_{m+1}}(Q)$ we have
\begin{equation}\label{eq:randomization nondyadic}
  \E\big[\Lambda(\mu_1h_1,\ldots,\mu_{m+1}h_{m+1})\big]=\Lambda(h_1,\ldots,h_{m+1})-\sum_{R\in\calF_Q}\Lambda(\ind_{3R}h_1,\ldots,\ind_{3R}h_m,\ind_Rh_{m+1}),
\end{equation}
where the series converges for any enumeration of $\calF_Q$. Lastly, for every realization of the random variables and every $R\in\calF_Q$, we have $\mu_i=0$ on $3R$ for some $i\in\{1,\ldots,m\}$ or $\mu_{m+1}=0$ on $R$.
\end{lemma}

\begin{proof}
By \eqref{eq:overlap}, for almost every $x$ at most $2\cdot3^d$ factors appear in the product defining $\mu_i(x)$, $i\leq m$, which gives the bound $0\leq\mu_i\leq2^{2\cdot3^d}$ almost everywhere. The bound for $\mu_{m+1}$ is clear. For the last assertion, fix $R\in\calF_Q$ and a realization of the random variables. By property \ref{it:rv product} of Lemma \ref{lem:random variables}, there is an $i\in\{1,\ldots,m+1\}$ with $\varepsilon^i_R=0$. In the case $i\leq m$ the factor $\varepsilon^i_R$ appears in the product defining $\mu_i(x)$ for every $x\in3R$, so that $\mu_i=0$ on $3R$; in the case $i=m+1$ we have $\mu_{m+1}=\varepsilon^{m+1}_R=0$ on $R$. It remains to prove \eqref{eq:randomization nondyadic}.

Assume first that $\calF_Q=\{R_1,\ldots,R_L\}$ is finite. For $\sigma\subseteq\{1,\ldots,L\}$ we set
\begin{equation*}
  C_\sigma:=\{x\in3Q\ :\ \{l\in\{1,\ldots,L\}:x\in3R_l\}=\sigma\},\qquad\varepsilon^i_\sigma:=\prod_{l\in\sigma}\varepsilon^i_{R_l}.
\end{equation*}
The sets $C_\sigma$ form a partition of $3Q$, we have $\mu_i=\sum_{\sigma}\varepsilon^i_\sigma\ind_{C_\sigma}$ for $i\leq m$, and
\begin{equation}\label{eq:cells}
  \sum_{\sigma\ni l}\ind_{C_\sigma}=\ind_{3R_l},\qquad l=1,\ldots,L.
\end{equation}
As in the proof of Lemma \ref{lem:randomization dyadic}, we also set $R_0:=G_Q$ and $\varepsilon^{m+1}_{R_0}:=1$. By multilinearity,
\begin{equation*}
  \Lambda(\mu_1h_1,\ldots,\mu_{m+1}h_{m+1})=\sum_{\sigma_1,\ldots,\sigma_m}\sum_{l=0}^{L}\Big(\prod_{i=1}^{m}\varepsilon^i_{\sigma_i}\Big)\varepsilon^{m+1}_{R_l}\Lambda(\ind_{C_{\sigma_1}}h_1,\ldots,\ind_{C_{\sigma_m}}h_m,\ind_{R_l}h_{m+1}).
\end{equation*}
Fix $\sigma_1,\ldots,\sigma_m$ and $l$. For $l'\in\{1,\ldots,L\}$, let $I_{l'}$ be the set of all $i\in\{1,\ldots,m\}$ with $l'\in\sigma_i$, together with the index $m+1$ if $l'=l$. By the independence of the random vectors associated with different cubes and by \eqref{eq:rv moments},
\begin{equation*}
  \E\Big[\Big(\prod_{i=1}^{m}\varepsilon^i_{\sigma_i}\Big)\varepsilon^{m+1}_{R_l}\Big]=\prod_{l'=1}^{L}\E\Big[\prod_{i\in I_{l'}}\varepsilon^i_{R_{l'}}\Big]=
  \begin{cases}
    0, & \text{if } l\geq1\text{ and }l\in\sigma_i\text{ for all }i=1,\ldots,m,\\
    1, & \text{otherwise}.
  \end{cases}
\end{equation*}
Therefore, using \eqref{eq:cells},
\begin{equation*}
\begin{split}
  \E\big[\Lambda(\mu_1h_1,\ldots,\mu_{m+1}h_{m+1})\big]
  &=\Lambda(h_1,\ldots,h_{m+1})-\sum_{l=1}^{L}\sum_{\sigma_1,\ldots,\sigma_m\ni l}\Lambda(\ind_{C_{\sigma_1}}h_1,\ldots,\ind_{C_{\sigma_m}}h_m,\ind_{R_l}h_{m+1})\\
  &=\Lambda(h_1,\ldots,h_{m+1})-\sum_{l=1}^{L}\Lambda(\ind_{3R_l}h_1,\ldots,\ind_{3R_l}h_m,\ind_{R_l}h_{m+1}),
\end{split}
\end{equation*}
which is \eqref{eq:randomization nondyadic}.

Assume now that $\calF_Q=\{R_1,R_2,\ldots\}$ is countably infinite, and for $L\geq1$ let $\mu_i^L$ be the multipliers associated with the finite collection $\{R_1,\ldots,R_L\}$. Fix a realization of the random variables. For $i\leq m$ and almost every $x\in3Q$, only finitely many cubes $R_l$ satisfy $x\in3R_l$ by \eqref{eq:overlap}, and thus $\mu^L_i(x)=\mu_i(x)$ as soon as $L$ is so large that $l\leq L$ for all these cubes $R_l$. Since $\abs{\mu_i^Lh_i}\leq2^{2\cdot3^d}\abs{h_i}$ almost everywhere, the dominated convergence theorem shows that $\mu_i^Lh_i\to\mu_ih_i$ in $L^{p_i}(\R^d)$. The same holds for $i=m+1$, exactly as in the proof of Lemma \ref{lem:randomization dyadic}. We may now conclude as in the proof of Lemma \ref{lem:randomization dyadic}, using the boundedness of $\Lambda$, the dominated convergence theorem on the probability space, and the finite case.
\end{proof}

\subsection{From local asymmetric sparse domination to convex body domination}
The following theorem is the asymmetric counterpart of Theorem \ref{thm:local dyadic}; compare with the proof of \cite[Theorem 3.4]{LL}:

\begin{theorem}\label{thm:local nondyadic}
Let $p_1,\ldots,p_{m+1}\in(1,\infty)$ with $\sum_{i=1}^{m+1}\frac{1}{p_i}=1$, and let $\Lambda\colon L^{p_1}(\R^d)\times\cdots\times L^{p_{m+1}}(\R^d)\to\C$ be a bounded $(m+1)$-linear form. Suppose that there are constants $C_0>0$ and $\Gamma\geq1$ such that for every $Q\in\calD$, all $f_1,\ldots,f_m\in L^{\infty}(3Q)$ and all $g\in L^{\infty}(Q)$ there is a family $\calS_Q\subseteq\calD(Q)$ with
\begin{equation}\label{eq:local hypothesis nondyadic}
  \sum_{P\in\calS_Q}\abs{P}\leq\Gamma\abs{Q}\qquad\text{and}\qquad\abs{\Lambda(f_1,\ldots,f_m,g)}\leq C_0\sum_{P\in\calS_Q}\abs{P}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,3P}\Big)\ave{g}_{s,P}.
\end{equation}
Then, for all $\vec{f}_j\in L^{\infty}_c(\R^d;\C^{n_j})$, $j=1,\ldots,m$, and all $\vec{g}\in L^{\infty}_c\big(\R^d;\bigotimes_{j=1}^{m}\C^{n_j}\big)$, there exists a $\frac12$-sparse family $\calS\subseteq\calD$ such that
\begin{equation*}
  \abs{\Lambda(\vec{f}_1,\ldots,\vec{f}_m,\vec{g})}\lesssim_{d,m}n\,N^{\frac1r+\frac1s}\,\Gamma\,C_0\sum_{P\in\calS}\abs{P}\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(3P)}\Big)\cdot\cb{\vec{g}}_{L^{s}(P)},
\end{equation*}
where $n=\prod_{j=1}^{m}n_j$ and $N=n+\sum_{j=1}^{m}n_j$.
\end{theorem}

\begin{proof}
The proof follows the lines of the proof of Theorem \ref{thm:local dyadic}, so we concentrate on the necessary changes.

\emph{Step 1: the main estimate on a fixed cube.} Fix $Q\in\calD$. We claim that there exists a collection $\calF_Q\subseteq\calD(Q)$ of pairwise disjoint cubes with $\sum_{R\in\calF_Q}\abs{R}\leq\frac12\abs{Q}$ such that
\begin{equation}\label{eq:main estimate nondyadic}
\begin{split}
  &\Big|\Lambda(\ind_{3Q}\vec{f}_1,\ldots,\ind_{3Q}\vec{f}_m,\ind_Q\vec{g})-\sum_{R\in\calF_Q}\Lambda(\ind_{3R}\vec{f}_1,\ldots,\ind_{3R}\vec{f}_m,\ind_R\vec{g})\Big|\\
  &\qquad\leq c\,n\,N^{\frac1r+\frac1s}\,\Gamma\,C_0\,\abs{Q}\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(3Q)}\Big)\cdot\cb{\vec{g}}_{L^{s}(Q)},
\end{split}
\end{equation}
where $c:=2^{2\cdot3^dm+1}(2\cdot81^d)^{m+1}$. Let $A_1,\ldots,A_m$ be the invertible matrices of Lemma \ref{lem:Auerbach} applied with $X_j=L^{r_j}(3Q)$, $Y=L^s(Q)$ and $\vec{x}_j=\vec{f}_j$, and define $\vec{f}_j^{\,Q}:=A_j\vec{f}_j$ and $\vec{g}^{\,Q}:=\big(\bigotimes_{j=1}^{m}A_j\big)^{-\top}\vec{g}$, with components $f^Q_{j,k}$ and $g^Q_{\bk}$, so that
\begin{equation}\label{eq:Auerbach applied nondyadic}
  \sum_{\bk\in\calI}\Big(\prod_{j=1}^{m}\ave{f^Q_{j,k_j}}_{r_j,3Q}\Big)\ave{g^Q_{\bk}}_{s,Q}\leq n\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(3Q)}\Big)\cdot\cb{\vec{g}}_{L^{s}(Q)}.
\end{equation}
Let $\calF_Q$ be the collection of cubes given by Lemma \ref{lem:stopping nondyadic} applied to the functions $f^Q_{j,k}\in L^{r_j}(3Q)$, $k=1,\ldots,n_j$, $j=1,\ldots,m$, and $g^Q_{\bk}\in L^s(Q)$, $\bk\in\calI$; the total number of these functions is $N$. By the second estimate in \eqref{eq:stopping nondyadic 1}, we may consider the random multipliers $\mu_1,\ldots,\mu_{m+1}$ of Lemma \ref{lem:randomization nondyadic} associated with $\calF_Q$. Arguing as in the proof of \eqref{eq:randomization applied dyadic}, with Lemma \ref{lem:randomization nondyadic} in place of Lemma \ref{lem:randomization dyadic}, we obtain
\begin{equation}\label{eq:randomization applied nondyadic}
\begin{split}
  &\Lambda(\ind_{3Q}\vec{f}_1,\ldots,\ind_{3Q}\vec{f}_m,\ind_Q\vec{g})-\sum_{R\in\calF_Q}\Lambda(\ind_{3R}\vec{f}_1,\ldots,\ind_{3R}\vec{f}_m,\ind_R\vec{g})\\
  &\qquad=\sum_{\bk\in\calI}\E\big[\Lambda(\mu_1\ind_{3Q}f^Q_{1,k_1},\ldots,\mu_m\ind_{3Q}f^Q_{m,k_m},\mu_{m+1}\ind_Qg^Q_{\bk})\big].
\end{split}
\end{equation}
Fix $\bk\in\calI$ and a realization of the random variables, and let $\calS_Q\subseteq\calD(Q)$ be the family given by the assumption \eqref{eq:local hypothesis nondyadic} applied to the functions $\mu_j\ind_{3Q}f^Q_{j,k_j}\in L^{\infty}(3Q)$, $j=1,\ldots,m$, and $\mu_{m+1}\ind_Qg^Q_{\bk}\in L^{\infty}(Q)$. If $P\in\calS_Q$ is contained in some $R\in\calF_Q$, then $3P\subseteq3R$, and thus the last assertion of Lemma \ref{lem:randomization nondyadic} shows that
\begin{equation*}
  \Big(\prod_{j=1}^{m}\ave{\mu_jf^Q_{j,k_j}}_{r_j,3P}\Big)\ave{\mu_{m+1}g^Q_{\bk}}_{s,P}=0.
\end{equation*}
For the remaining cubes $P\in\calS_Q$ we use the bounds $0\leq\mu_j\leq2^{2\cdot3^d}$, $j\leq m$, and $0\leq\mu_{m+1}\leq2$, together with \eqref{eq:stopping nondyadic 2}. Since $\frac1r+\frac1s\leq m+1$, this yields
\begin{equation*}
\begin{split}
  \abs{\Lambda(\mu_1\ind_{3Q}f^Q_{1,k_1},\ldots,\mu_{m+1}\ind_Qg^Q_{\bk})}
  &\leq C_0\sum_{P\in\calS_Q}\abs{P}\Big(\prod_{j=1}^{m}\ave{\mu_jf^Q_{j,k_j}}_{r_j,3P}\Big)\ave{\mu_{m+1}g^Q_{\bk}}_{s,P}\\
  &\leq c\,N^{\frac1r+\frac1s}\,\Gamma\,C_0\,\abs{Q}\Big(\prod_{j=1}^{m}\ave{f^Q_{j,k_j}}_{r_j,3Q}\Big)\ave{g^Q_{\bk}}_{s,Q}.
\end{split}
\end{equation*}
Taking expectations, summing over $\bk\in\calI$ and using \eqref{eq:randomization applied nondyadic} and \eqref{eq:Auerbach applied nondyadic}, we arrive at \eqref{eq:main estimate nondyadic}.

\emph{Step 2: iteration.} We choose $Q_0\in\calD$ containing the supports of $\vec{f}_1,\ldots,\vec{f}_m$ and $\vec{g}$, and we define $\calS_K$, $K\geq0$, and $\calS$ exactly as in Step 2 of the proof of Theorem \ref{thm:local dyadic}, using the collections $\calF_Q$ of Step 1 above. Then $\calS$ is $\frac12$-sparse, and iterating \eqref{eq:main estimate nondyadic} we obtain, for every $K_0\geq1$,
\begin{equation*}
\begin{split}
  \abs{\Lambda(\vec{f}_1,\ldots,\vec{f}_m,\vec{g})}
  &\leq c\,n\,N^{\frac1r+\frac1s}\,\Gamma\,C_0\sum_{K=0}^{K_0-1}\sum_{Q\in\calS_K}\abs{Q}\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(3Q)}\Big)\cdot\cb{\vec{g}}_{L^{s}(Q)}\\
  &\qquad+\sum_{R\in\calS_{K_0}}\abs{\Lambda(\ind_{3R}\vec{f}_1,\ldots,\ind_{3R}\vec{f}_m,\ind_R\vec{g})}.
\end{split}
\end{equation*}
As in the proof of Theorem \ref{thm:local dyadic}, the boundedness of $\Lambda$ and the condition $\sum_{i=1}^{m+1}\frac{1}{p_i}=1$ show that each term of the last sum is bounded by a constant multiple of $\abs{R}$, where the constant is independent of $R$ and $K_0$. Since $\sum_{R\in\calS_{K_0}}\abs{R}\leq2^{-K_0}\abs{Q_0}$, the last sum tends to zero as $K_0\to\infty$, and the proof is complete.
\end{proof}

\subsection{Proof of Theorem \ref{thm:main}}
We are now in a position to prove our main result. In fact, we prove the following more precise statement, which is the multilinear counterpart of \cite[Theorem 3.4]{LL}:

\begin{theorem}\label{thm:main nondyadic}
Let $m$, $r_1,\ldots,r_m,s$, $\Lambda$, $\Csp$ and $\eta$ be as in Theorem \ref{thm:main}, and let $\calD$ be a dyadic lattice. Then, for all $\vec{f}_j\in L^{\infty}_c(\R^d;\C^{n_j})$, $j=1,\ldots,m$, and all $\vec{g}\in L^{\infty}_c\big(\R^d;\bigotimes_{j=1}^{m}\C^{n_j}\big)$, there exists a $\frac12$-sparse family $\calS\subseteq\calD$ such that
\begin{equation}\label{eq:main nondyadic}
  \abs{\Lambda(\vec{f}_1,\ldots,\vec{f}_m,\vec{g})}\lesssim n\,N^{\frac1r+\frac1s}\,\eta^{-1}\,\Csp\sum_{P\in\calS}\abs{P}\ \calK\Big(\bigotimes_{j=1}^{m}\cb{\vec{f}_j}_{L^{r_j}(3P)}\Big)\cdot\cb{\vec{g}}_{L^{s}(P)},
\end{equation}
where $n=\prod_{j=1}^{m}n_j$, $N=n+\sum_{j=1}^{m}n_j$, and the implicit constant depends only on $d,m,r_1,\ldots,r_m$ and $s$.
\end{theorem}

\begin{proof}
By Lemma \ref{lem:continuity}, there are exponents $p_1,\ldots,p_{m+1}\in(1,\infty)$ with $\sum_{i=1}^{m+1}\frac{1}{p_i}=1$ such that $\Lambda$ extends to a bounded $(m+1)$-linear form on $L^{p_1}(\R^d)\times\cdots\times L^{p_{m+1}}(\R^d)$. We check that this extension satisfies the assumption \eqref{eq:local hypothesis nondyadic} of Theorem \ref{thm:local nondyadic}.

Combining the assumption \eqref{eq:main hypothesis} with Lemma \ref{lem:reduction}, we see that for all $f_1,\ldots,f_m,g\in L^{\infty}_c(\R^d)$ there exists a $\frac12$-sparse family $\calT\subseteq\calD$ such that
\begin{equation}\label{eq:asymmetric global}
  \abs{\Lambda(f_1,\ldots,f_m,g)}\leq c_{d,m}\,\eta^{-1}\,\Csp\sum_{R\in\calT}\abs{R}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,3R}\Big)\ave{g}_{s,R},
\end{equation}
where $c_{d,m}$ depends only on $d$ and $m$. Fix now $Q\in\calD$, $f_1,\ldots,f_m\in L^{\infty}(3Q)$ and $g\in L^{\infty}(Q)$, and let $\calT$ be as in \eqref{eq:asymmetric global}. We argue exactly as in the proof of Proposition \ref{prop:localization dyadic}; compare with \cite[Section 3]{LL}. Let $R\in\calT$. If $R$ and $Q$ are disjoint, then $\ave{g}_{s,R}=0$. If $R\supsetneq Q$ and $\ell(R)=2^{\kappa}\ell(Q)$ with $\kappa\geq1$, then $3Q\subseteq3R$, and the computation in the proof of Proposition \ref{prop:localization dyadic}, with the averages of the functions $f_j$ taken over $3R$ and $3Q$ in place of $R$ and $Q$, shows that the corresponding summand in \eqref{eq:asymmetric global} is equal to $2^{-\kappa\gamma}\abs{Q}\big(\prod_{j=1}^{m}\ave{f_j}_{r_j,3Q}\big)\ave{g}_{s,Q}$, where $\gamma=d\big(\frac1r+\frac1s-1\big)>0$. Hence, setting $\calS_Q:=\{R\in\calT:R\subseteq Q\}\cup\{Q\}$, we deduce from \eqref{eq:asymmetric global} that
\begin{equation*}
  \abs{\Lambda(f_1,\ldots,f_m,g)}\leq c_\gamma\,c_{d,m}\,\eta^{-1}\,\Csp\sum_{P\in\calS_Q}\abs{P}\Big(\prod_{j=1}^{m}\ave{f_j}_{r_j,3P}\Big)\ave{g}_{s,P},\qquad\sum_{P\in\calS_Q}\abs{P}\leq3\abs{Q},
\end{equation*}
with $c_\gamma=(1-2^{-\gamma})^{-1}$; in the second estimate we used that $\calT$ is $\frac12$-sparse. Thus, \eqref{eq:local hypothesis nondyadic} holds with $C_0=c_\gamma c_{d,m}\eta^{-1}\Csp$ and $\Gamma=3$, and \eqref{eq:main nondyadic} follows from Theorem \ref{thm:local nondyadic}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
Let $\calD$ be any dyadic lattice and let $\calS'\subseteq\calD$ be the $\frac12$-sparse family of Theorem \ref{thm:main nondyadic}. Then the family $\calS:=\{3P:P\in\calS'\}$ is $\frac{1}{2\cdot3^d}$-sparse, as one sees by taking $E_{3P}:=E_P$. Moreover, for every cube $P$ we have
\begin{equation}\label{eq:dilation of convex body}
  \cb{\vec{g}}_{L^s(P)}\subseteq3^{\frac ds}\cb{\vec{g}}_{L^s(3P)}.
\end{equation}
Indeed, by \eqref{eq:convex body Lp}, every element of $\cb{\vec{g}}_{L^s(P)}$ is of the form
\begin{equation*}
  \frac{1}{\abs{P}}\int_P\vec{g}\varphi\ud x=\frac{1}{\abs{3P}}\int_{3P}\vec{g}\,(3^d\ind_P\varphi)\ud x\qquad\text{with}\qquad\Norm{3^d\ind_P\varphi}{L^{s'}(3P)}=3^{\frac ds}\Norm{\varphi}{L^{s'}(P)}\leq3^{\frac ds}.
\end{equation*}
Using \eqref{eq:dilation of convex body} and $\abs{P}\leq\abs{3P}$ in \eqref{eq:main nondyadic}, we obtain \eqref{eq:main conclusion}.
\end{proof}

\section{Sparse domination of iterated commutators}\label{sec:commutators}

In this section we prove Corollary \ref{cor:commutators}. The idea, which goes back to \cite{IPRR2021,IPT2022} in the linear case (see also \cite[Lemma 7.2 and Examples 7.6 and 7.7]{Hytonen2024} and \cite[Corollary 2.9]{LL}), is to apply convex body domination to suitable vector-valued functions built from the symbols.

\begin{proof}[Proof of Corollary \ref{cor:commutators}]
Fix a multi-index $\alpha=(\alpha_1,\ldots,\alpha_m)$, symbols $b_1,\ldots,b_m\in L^{\infty}_{\mathrm{loc}}(\R^d)$ and functions $f_1,\ldots,f_m,g\in L^{\infty}_c(\R^d)$. We apply Theorem \ref{thm:main} with $n_i:=\alpha_i+1$, $i=1,\ldots,m$. It is convenient to index the coordinates of $\C^{n_i}$ by $k\in\{0,1,\ldots,\alpha_i\}$ and, accordingly, the coordinates of $\bigotimes_{i=1}^{m}\C^{n_i}$ by $\bk=(k_1,\ldots,k_m)$ with $0\leq k_i\leq\alpha_i$. We define $\vec{F}_i\in L^{\infty}_c(\R^d;\C^{n_i})$ and $\vec{G}\in L^{\infty}_c\big(\R^d;\bigotimes_{i=1}^{m}\C^{n_i}\big)$ by
\begin{equation*}
  \vec{F}_i:=\Big((-1)^{k}\binom{\alpha_i}{k}b_i^{k}f_i\Big)_{k=0}^{\alpha_i},\quad i=1,\ldots,m,\qquad\vec{G}:=\Big(\prod_{i=1}^{m}b_i^{\alpha_i-k_i}\,g\Big)_{\bk}.
\end{equation*}
By the definitions \eqref{eq:intro extension} and \eqref{eq:commutator form} and by the multilinearity of $\Lambda$, we have
\begin{equation*}
  \Lambda(\vec{F}_1,\ldots,\vec{F}_m,\vec{G})=\Lambda^{\alpha}_{\vec{b}}(f_1,\ldots,f_m,g).
\end{equation*}
Hence, by Theorem \ref{thm:main}, there exists a $\frac{1}{2\cdot3^d}$-sparse family of cubes $\calS$ such that
\begin{equation}\label{eq:commutator cbd}
  \abs{\Lambda^{\alpha}_{\vec{b}}(f_1,\ldots,f_m,g)}\lesssim\eta^{-1}\Csp\sum_{Q\in\calS}\abs{Q}\ \calK\Big(\bigotimes_{i=1}^{m}\cb{\vec{F}_i}_{L^{r_i}(Q)}\Big)\cdot\cb{\vec{G}}_{L^{s}(Q)},
\end{equation}
where the implicit constant depends only on $d,m,r_1,\ldots,r_m,s$ and $\alpha$.

Fix $Q\in\calS$ and constants $c_{i,Q}\in\C$, $i=1,\ldots,m$. By Lemma \ref{lem:hull},
\begin{equation*}
  \calK\Big(\bigotimes_{i=1}^{m}\cb{\vec{F}_i}_{L^{r_i}(Q)}\Big)\cdot\cb{\vec{G}}_{L^{s}(Q)}=\sup\Big|\Big(\bigotimes_{i=1}^{m}u_i\Big)\cdot v\Big|,
\end{equation*}
where the supremum is taken over all $u_i\in\cb{\vec{F}_i}_{L^{r_i}(Q)}$, $i=1,\ldots,m$, and all $v\in\cb{\vec{G}}_{L^s(Q)}$. By \eqref{eq:convex body Lp}, such vectors are of the form
\begin{equation*}
  u_i=\frac{1}{\abs{Q}}\int_Q\vec{F}_i(y_i)\varphi_i(y_i)\ud y_i,\qquad v=\frac{1}{\abs{Q}}\int_Q\vec{G}(x)\psi(x)\ud x,
\end{equation*}
with $\Norm{\varphi_i}{L^{r_i'}(Q)}\leq1$ and $\Norm{\psi}{L^{s'}(Q)}\leq1$. By the binomial theorem,
\begin{equation*}
\begin{split}
  \Big(\bigotimes_{i=1}^{m}u_i\Big)\cdot v
  &=\frac{1}{\abs{Q}^{m+1}}\int_Q\int_{Q^m}\sum_{\bk}\prod_{i=1}^{m}\Big[(-1)^{k_i}\binom{\alpha_i}{k_i}b_i(y_i)^{k_i}b_i(x)^{\alpha_i-k_i}\Big]\\
  &\qquad\qquad\qquad\qquad\times\prod_{i=1}^{m}f_i(y_i)\varphi_i(y_i)\,g(x)\psi(x)\ud\vec{y}\ud x\\
  &=\frac{1}{\abs{Q}^{m+1}}\int_Q\int_{Q^m}\prod_{i=1}^{m}\big(b_i(x)-b_i(y_i)\big)^{\alpha_i}\prod_{i=1}^{m}f_i(y_i)\varphi_i(y_i)\,g(x)\psi(x)\ud\vec{y}\ud x.
\end{split}
\end{equation*}
Next, we use the elementary inequality
\begin{equation*}
  \abs{b_i(x)-b_i(y_i)}^{\alpha_i}\leq2^{\alpha_i}\big(\abs{b_i(x)-c_{i,Q}}^{\alpha_i}+\abs{b_i(y_i)-c_{i,Q}}^{\alpha_i}\big),
\end{equation*}
which gives
\begin{equation*}
  \prod_{i=1}^{m}\abs{b_i(x)-b_i(y_i)}^{\alpha_i}\leq2^{\abs{\alpha}}\sum_{\sigma\subseteq\{1,\ldots,m\}}\prod_{i\in\sigma}\abs{b_i(y_i)-c_{i,Q}}^{\alpha_i}\prod_{i\notin\sigma}\abs{b_i(x)-c_{i,Q}}^{\alpha_i},
\end{equation*}
where $\abs{\alpha}:=\alpha_1+\cdots+\alpha_m$. Therefore, by H\"older's inequality in each of the variables $y_1,\ldots,y_m,x$,
\begin{equation*}
  \Big|\Big(\bigotimes_{i=1}^{m}u_i\Big)\cdot v\Big|\leq2^{\abs{\alpha}}\sum_{\sigma\subseteq\{1,\ldots,m\}}\Big(\prod_{i\in\sigma}\ave{(b_i-c_{i,Q})^{\alpha_i}f_i}_{r_i,Q}\Big)\Big(\prod_{i\notin\sigma}\ave{f_i}_{r_i,Q}\Big)\Big\langle\prod_{i\notin\sigma}(b_i-c_{i,Q})^{\alpha_i}\,g\Big\rangle_{s,Q}.
\end{equation*}
Taking the supremum over all $u_i$ and $v$ as above and substituting into \eqref{eq:commutator cbd}, we obtain the claim.
\end{proof}

\begin{remark}
Applying Theorem \ref{thm:main dyadic} instead of Theorem \ref{thm:main} in the proof above, one obtains the dyadic version of Corollary \ref{cor:commutators}: if the sparse families in the assumption are contained in a fixed dyadic lattice $\calD$, then the conclusion holds with a $\frac12$-sparse family $\calS\subseteq\calD$.
\end{remark}

\section*{Declarations}

\subsection*{Acknowledgments} Not applicable.

\subsection*{Research ethics} Not applicable.

\subsection*{Author contributions} This has been a joint collaboration in all senses.

\subsection*{Competing interests} The authors state no conflict of interest.

\subsection*{Research funding}
S. L. was supported by the ERC Synergy grant HALF 101224275.

\subsection*{Data availability}
Not applicable.

\subsection*{AI disclosure statement}
Claude (Anthropic), accessed through Claude Code, was used in the development of the proofs and in the writing of this paper. More precisely, starting from the paper \cite{LL} and from an initial plan of the authors, the statements and proofs of all the results of this paper were developed in a series of conversations with Claude. This concerns the preliminary material of Section \ref{sec:prelim}, including the multilinear Auerbach reduction in Lemma \ref{lem:Auerbach}, the construction of the random variables and of the random multipliers in Section \ref{sec:random}, the dyadic and the non-dyadic versions of the main result in Sections \ref{sec:dyadic} and \ref{sec:nondyadic}, and the application to iterated commutators in Section \ref{sec:commutators}. However, the statement of Theorem \ref{thm:main}, including the definition \eqref{eq:intro extension} was provided by the authors. Moreover, we emphasize that the statement of Lemma \ref{lem:random variables} reflects an original insight of the authors and that the lemma plays a central role in this paper. Claude also produced a first draft of the whole text, including the introduction, and it was subsequently used to check the arguments for errors, to verify the references and to revise the exposition. Some parts of the paper, but not all, have been checked by the authors. The authors take full responsibility for the content of this paper.

\end{document}